\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=.97in,vmargin=.91in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp incidence bounds for points and transverse varieties},pdfauthor={Mark Lewko}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathcal P}
\newcommand{\XX}{\mathcal X}
\newcommand{\II}{\mathcal I}
\newcommand{\sm}{\smallsetminus}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Fam}{\mathcal F}
\newcommand{\cost}{\mathcal B}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\M}{\mathcal M}
\newcommand{\G}{\mathrm{GL}}
\newcommand{\one}{\mathbf 1}
\newcommand{\im}{\operatorname{im}}
\newcommand{\nr}[2]{\|#1\|_{#2,\infty}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}}
\newcommand{\termhead}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\begin{document}
\title{Sharp incidence bounds for points and transverse varieties}
\author{Mark Lewko}
\date{}
\begin{abstract}
We remove the $\varepsilon$ loss in the incidence theorem of Solymosi
and Tao. More generally, let $P$ be a set of $m$ points in $\R^d$
and let $\XX$ be a family of $n$ algebraic varieties of dimension at
most $k$ and total degree $\Delta$. Suppose that the incidences
are at smooth points, that any two distinct points lie on at most
$b$ varieties, and that among any $r+1$ varieties through a point
of $P$ there are two whose tangent spaces intersect only at that
point. We prove that the number of incidences is at most
\[
                       rm+n+C_k b^{1/3}(m\Delta)^{2/3}.
\]
The estimate holds for an arbitrary subset of the incidences,
with the hypotheses imposed only on this subset. We also obtain
estimates involving $s$ points and $h$ tangent spaces, treat
certain families with tangencies and give applications to
matrices and polynomial images of finite sets.
\end{abstract}
\maketitle

\section{Introduction}

Let $P$ be a finite set of points in $\R^d$ and let $\XX$ be a
finite family of algebraic varieties in $\C^d$. Write $m:=|P|$,
$n:=|\XX|$ and
\[
             I(P,\XX):=|\{(p,X)\in P\times\XX:p\in X\}|.
\]
For lines in $\R^2$ the Szemer\'edi--Trotter theorem \cite{SzT} gives
\begin{equation}\label{stplane}
             I(P,\XX)\lesssim (mn)^{2/3}+m+n.
\end{equation}
Solymosi and Tao \cite[Theorem 2.1]{ST} proved a higher dimensional
analogue for $k$-dimensional varieties in $\R^d$, $d\ge2k$.
Under the hypotheses of Corollary~\ref{STcor} and the additional
assumption that any two varieties have at most $C_0$ common points
in $P$, their estimate for $\varepsilon>0$ is
\begin{equation}\label{oldST}
 I(P,\XX)\le C_{k,C_0,\varepsilon}m^{2/3+\varepsilon}n^{2/3}
                         +\tfrac32(m+n).
\end{equation}
They conjectured that one can take $\varepsilon=0$
\cite[Remarks 5.8 and 5.9]{ST}. We prove this and give a more
general estimate in which the degrees of the varieties enter
only through their sum.

As in \cite{ST}, we allow an arbitrary subset of the incidences
$\II\subseteq\{(p,X)\in P\times\XX:p\in X\}$. Write
\[
  P_X:=\{p:(p,X)\in\II\},\qquad
  \XX_p:=\{X:(p,X)\in\II\},\qquad
  I:=|\II|,\qquad
  \Delta:=\sum_{X\in\XX}\deg X.
\]
A variety is irreducible and its degree is that of its projective
closure. At a smooth point $p$ of $X$ we denote by $T_pX$ the complex
tangent space translated to the origin. We say that $X$ and $Y$
are transverse at $p$ if
\begin{equation}\label{transcondition}
                         T_pX\cap T_pY=\{0\}.
\end{equation}

\pdfbookmark[2]{Main incidence theorem}{bmfirstthm}
\begin{theorem}\label{firstthm}
Let $P\subset\R^d$ be a set of $m$ points and let $\XX$ be a family
of $n$ varieties in $\C^d$ of dimension at most $k$. Suppose that
$p$ is a smooth point of $X$ whenever $(p,X)\in\II$. Let $b\ge1$
and let $r$ be a positive integer. Assume that
\begin{enumerate}
\item[(i)] for any two distinct points $p,q\in P$,
\begin{equation}\label{twopoints}
                         |\XX_p\cap\XX_q|\le b,
\end{equation}
\item[(ii)] for every $p\in P$, any $r+1$ members of $\XX_p$
include a pair transverse at $p$.
\end{enumerate}
Then
\begin{equation}\label{first}
                 I\le rm+n+C_k b^{1/3}(m\Delta)^{2/3}.
\end{equation}
\end{theorem}

The constant in \eqref{first} depends only on $k$. In particular,
if the tangent spaces at each point have pairwise zero intersection,
we may take $r=1$. If in addition $b$ and the average degree
$\Delta/n$ are bounded, this gives the bound in \eqref{stplane}
with a constant depending only on $k$ and these bounds.

\pdfbookmark[2]{Solymosi and Tao without the epsilon loss}{bmSTcor}
\begin{cor}[Solymosi--Tao without the $\varepsilon$]\label{STcor}
Let $d\ge2k$ and $C_0\ge1$. Suppose the members of $\XX$ have
dimension $k$ and degree at most $C_0$, and that any two distinct
points of $P$ are incident in $\II$ to at most $C_0$ common
members of $\XX$. For each $(p,X)\in\II$ suppose that $p$ is
smooth on $X$ and that $T_pX\cap\R^d$ has real dimension $k$.
Suppose further that for distinct $X,Y\in\XX_p$ the real tangent
spaces at $p$ have zero intersection. Then
\begin{equation}\label{ST}
                      I\le m+n+C_k C_0(mn)^{2/3}.
\end{equation}
\end{cor}
\begin{proof}
Since $\dim_{\R}(T_pX\cap\R^d)=\dim_{\C} T_pX$, the complex span
of $T_pX\cap\R^d$ is $T_pX$. Thus the hypothesis on real tangent
spaces implies \eqref{transcondition}. Applying
Theorem~\ref{firstthm} with $r=1$, $b=C_0$ and $\Delta\le C_0n$
gives \eqref{ST}.
\end{proof}

These are hypotheses (i), (iii), (iv) and (v) of
\cite[Theorem 2.1]{ST}, with each variety identified with its
real locus when counting incidences. For \eqref{oldST}, which
also holds for selected incidences, Solymosi and Tao further
assume that two distinct varieties have at most $C_0$ common
selected points. We do not use this assumption. In the transverse
case each such point is isolated in the intersection, so that
B\'ezout already gives the bound $C_0^2$.

Two features of \eqref{first} are worth pointing out. First, if
$n-1$ varieties have degree one, the remaining variety may have
degree $n$ and we still have $\Delta<2n$. Second, $r$ occurs
only in the linear term. We may in fact replace $rm$ by
$\sum_{p\in P}r_p$ if (ii) holds at $p$ with $r_p$ in place of
$r$. For example, if all pairs are transverse except at a single
point, allowing arbitrary tangencies there costs at most $n$
additional incidences.

We write $A\lesssim B$, or equivalently $A=O(B)$, if $A\le CB$
for some absolute constant $C$. A subscript indicates the
parameters on which the constant may depend. All logarithms are
natural unless otherwise indicated. We say that $p$ is marked
on $X$ if $(p,X)\in\II$. Families may be indexed, in which case
we count indices throughout.

In Theorem~\ref{firstthm} we impose one condition on pairs of
points and another on pairs of varieties through a point. We
can replace pairs in (i) by $s$ points and the transverse pair in
(ii) by $h$ varieties, with $s$ and $h$ chosen independently.

\pdfbookmark[2]{The bound for s points and h tangent spaces}{bmhsintro}
\begin{theorem}\label{hsintro}
Let $P,\XX$ and $\II$ be as in Theorem~\ref{firstthm}, with the
same dimension and smoothness assumptions. Let $s,h\ge2$ and
$r\ge h-1$ be integers, and let $b\ge1$. In place of (i) and (ii)
assume that
\begin{enumerate}
\item[(i)] for any $s$ distinct points $p_1,\ldots,p_s\in P$,
\[
                   |\XX_{p_1}\cap\cdots\cap\XX_{p_s}|\le b,
\]
\item[(ii)] for every $p\in P$, among any $r+1$ members of $\XX_p$
there are $h$ distinct members $X_1,\ldots,X_h$ such that
\[
                  T_pX_1\cap\cdots\cap T_pX_h=\{0\}.
\]
\end{enumerate}
Then
\begin{equation}\label{hsintroeq}
 I\le rm+(s-1)n+
 C_{k,h,s}
 b^{\frac{h-1}{hs-1}}
 m^{\frac{s(h-1)}{hs-1}}
 \Delta^{\frac{h(s-1)}{hs-1}}.
\end{equation}
\end{theorem}

Taking $s=h=2$ gives Theorem~\ref{firstthm}. If every $h$
distinct members of $\XX_p$ have tangent spaces with zero
common intersection at $p$, we may take $r=h-1$. In particular,
for $h=2$ and $r=1$ we have
\[
        I\le m+(s-1)n+C_{k,s}
         b^{1/(2s-1)}m^{s/(2s-1)}\Delta^{(2s-2)/(2s-1)}.
\]
For bounded average degree these are the exponents of Pach and
Sharir \cite{PS} for plane curves with $s$ degrees of freedom.
Zahl \cite{Zahl} obtained these exponents for certain families
of surfaces in $\R^4$ when $m\le n^{(2s+2)/(3s)}$. See also
Do and Sheffer \cite[Theorem 1.6]{DS}.

For an example where $h>2$ is useful, consider planes in $\R^3$.
Any two of their direction spaces have nonzero intersection.
If any three normals at a marked point are linearly independent
and \eqref{twopoints} holds, we may take $h=3$, $r=s=2$ and obtain
\[
                   I\le 2m+n+C b^{2/5}m^{4/5}n^{3/5}.
\]
For $P\subset\C^d$ the estimates \eqref{first} and
\eqref{hsintroeq} hold with $\sum_X(\deg X)^2$ in place of
$\Delta$ (Section~\ref{partitionstatement}). Theorem~\ref{transverse}
gives the local form of both estimates under a weaker counting
hypothesis.

\subsection*{Flats}
T\'oth \cite{Toth} extended \eqref{stplane} to complex lines in
$\C^2$ (see also Zahl \cite{Zahl}). A complex line is a real
two-plane in $\R^4$, and two distinct complex lines intersect in
at most one point. T\'oth \cite[Conjecture 6]{Toth} conjectured
the same estimate for $k$-flats in $\R^{2k}$ with this intersection
property. Here a $k$-flat is a translate of a $k$-dimensional
linear subspace. Solymosi and Tao \cite[Corollary 2.4]{ST} proved
\eqref{oldST} in this setting. For two-planes in $\R^4$ Zahl
\cite[Corollary 1.2]{Zahl} proved \eqref{stplane} when $m\le n$.

\pdfbookmark[2]{Corollary for flats}{bmflatfirst}
\begin{cor}\label{flatfirst}
Let $\XX$ be a family of $n$ flats of dimensions at most $k$ in
$\R^d$ or $\C^d$. Suppose any two distinct members intersect in at
most one point. Then for any set $P$ of $m$ points,
\begin{equation}\label{flatbasic}
                  I(P,\XX)\le m+n+C_k(mn)^{2/3}.
\end{equation}
\end{cor}
\begin{proof}
For real flats take their complexifications. Since the degree
of a flat is one, both the real and complex point estimates give
\begin{equation}\label{flat}
                   I\le rm+n+C_k b^{1/3}(mn)^{2/3}
\end{equation}
under the hypotheses of Theorem~\ref{firstthm}. Take $\II$ to
consist of all incidences. Any two distinct points belong to at
most one member of $\XX$. If $p\in X\cap Y$, then
$X\cap Y=p+(T_pX\cap T_pY)$, using real direction spaces for real
flats. Complexification preserves their intersection dimension.
Thus $r=b=1$ and \eqref{flat} gives \eqref{flatbasic}.
\end{proof}

The same argument gives \eqref{flatbasic} over any field of
characteristic zero. Indeed, the coordinates and coefficients of
the configuration lie in a finitely generated subfield, which
embeds in $\C$. This preserves incidences and ranks.

If $m=n=N$ we obtain $O_k(N^{4/3})$ in every
ambient dimension. To see that this exponent is sharp even for
$k$-flats in $\R^{2k}$, let $e_1$ be the first coordinate vector of
$\R^k$ and consider
\[
   y=ax+be_1,\qquad x,y\in\R^k,\quad 1\le a\le R,\quad 1\le b\le R^2,
\]
where $a,b$ are integers. Two different flats of the same slope
are disjoint. Two of different slopes meet in one point. Each of
the $R^3$ flats contains $R$ points of
\[
          \{(ie_1,je_1): 1\le i\le R,\ 1\le j\le 2R^2,\ i,j\in\mathbb Z\}.
\]
Thus $m=2R^3$, $n=R^3$ and $I=R^4$. Taking many flats through
one point, or many points on one flat, also shows why the
coefficients of the two linear terms in \eqref{flatbasic} are one.

\subsection*{Outline of the proof}
We describe the proof of Theorem~\ref{firstthm}. The essential point is the following partition result, for
which we assume only that $p$ is smooth on $X$ for each $(p,X)\in\II$. Given an integer
$1\le L\le m$, we partition $P$ into sets of size at most $L$ and
set aside some of the incidences so that
\begin{enumerate}
\item[(a)] for each $X\in\XX$, the points of $P_X$ whose incidences
with $X$ have been retained belong to at most
\begin{equation}\label{wantedvis}
                        C_k\deg(X)\sqrt{m/L}
\end{equation}
sets of the partition,
\item[(b)] if both $(p,X)$ and $(p,Y)$ are set aside, then
$T_pX\cap T_pY\ne\{0\}$.
\end{enumerate}
It is necessary to allow some incidences to be set aside.
For example, if all $m$ points lie on one line, the line meets
at least $m/L$ sets in any such partition.

By (ii) of Theorem~\ref{firstthm} and (b) we have set aside at
most $rm$ incidences. For each set $A$ of the partition and each
$X$ with a retained incidence in $A$, count one such incidence.
By (a) this accounts for at most $C_k\Delta\sqrt{m/L}$ incidences.
Each additional incidence with $X$ in $A$ gives a pair of distinct
points of $A$ incident to $X$. Summing over the partition and
using (i) gives
\begin{equation}\label{introbalance}
 I\le rm+C_k\Delta\sqrt{m/L}+b\sum_A\binom{|A|}{2}
   \le rm+C_k\Delta\sqrt{m/L}+bmL.
\end{equation}
Balancing the last two terms gives $L=(\Delta^2/(b^2m))^{1/3}$.
We give the details, including the cases where $L$ lies outside
$[1,m]$, in Section~\ref{counting}.

To motivate \eqref{wantedvis}, suppose first that $d=2k$.
A polynomial of degree $T$ partitions the complement of its zero
set into $O_k(T^{2k})$ connected components, of which a variety
$X$ of dimension $k$ meets at most $O_k(\deg(X)T^k)$
\cite[Theorem 1.5]{Walsh}. Thus taking $T^{2k}$ of order $m/L$
would give \eqref{wantedvis} for the open cells. The difficulty
is that all the points may lie on the zero set. For instance,
if the points lie on a line and $m/L$ is large compared with $T$,
any polynomial giving at most $L$ points per open cell must
vanish identically on the line.

We choose the degree according to the points. Write $h_E(T)$ for
the dimension of the space of restrictions to $E$ of polynomials
of degree at most $T$. On a line $h_E(T)=\min(|E|,T+1)$.

After a generic projection we may work in a dimension bounded
in terms of $k$. At the first stage we partition the points into
sets $E_i$ and choose degrees $T_i$, powers of two, so that
\[
  H=\sum_i h_{E_i}(T_i)\lesssim_k m/L,\qquad
  |A|\lesssim_k Lh_A(T_i)\quad(A\subseteq E_i).
\]
The first inequality bounds the sum of the ranks over the
partition. The second prevents a large subset of $E_i$ from
imposing too few conditions at degree $T_i$.

We use a different partitioning polynomial on each $E_i$. In the
ham sandwich argument we choose the spaces of bisecting polynomials
so that the points on the zero set in $E_i$ have rank at most
$c_k |E_i|/L$ at degree $T_i$. For $c_k$ sufficiently small the
second inequality then puts at most half the points on the zero
sets. We repeat the construction on these points with the same $L$.

The main step, Proposition~\ref{ranktheorem}, gives for each $X$
\begin{equation}\label{introH}
             \sum_i h_{E_{Xi}}(T_i)\lesssim_k\deg(X)\sqrt H,
\end{equation}
where $E_{Xi}$ denotes the marks of $X$ in $E_i$ that we keep
at this stage.
By two estimates of Walsh \cite{Walsh} the sum on the left bounds,
up to a constant, the number of cells visited by these marks.

It is important to have the square root of the sum in \eqref{introH}.
If there are $j$ equal summands in $H$, estimating at one degree
at a time would cost a factor $\sqrt j$. We work throughout in
degree $D=\max_i T_i$. Given any ordering of $E_i$, we choose
$O_k(h_{E_i}(T_i))$ points of $E_i$ so that the value at each $p\in E_i$
of any polynomial of degree at most $D$ is determined by its
derivatives of orders less than $D/T_i$ at chosen points no later
than $p$. This allows us to order the derivative conditions at
all degrees simultaneously, adapting an idea of Tidor, Yu and
Zhao \cite{TYZ}.

Let $N$ denote the dimension after projection. At each point $p$ we construct a space $U_p$ of Taylor
terms, closed under differentiation, with $\dim U_p\gtrsim_k D^N/H$.
For transverse $X,Y$ at $p$, Lemma~\ref{product} gives
\[
 \frac{\dim(U_p|_{T_pX})}{(D+1)^{\dim X}}
 \frac{\dim(U_p|_{T_pY})}{(D+1)^{\dim Y}}
 \ge \frac{\dim U_p}{(D+1)^N}\gtrsim_k\frac1H.
\]
We set aside the incidences for which the corresponding factor
is less than $c_k/\sqrt H$. Thus no transverse pair is set aside
at the same point. For each $X$ we choose a basis of evaluations
on each $E_{Xi}$ in degree $T_i$. At each such point we
have $\gtrsim_k D^{\dim X}/\sqrt H$ independent restrictions
to $T_pX$. Section~\ref{transfer} shows how to realize all these
restrictions by polynomials of degree at most $9D$ which are
independent on $X$. There are at most $O_k(\deg(X)D^{\dim X})$
such polynomials, giving \eqref{introH}.

Our use of real polynomial partitioning goes back to Guth and Katz
\cite{GK}. For related methods in the point-line problem over
arbitrary fields see \cite{Lew,MX,Yu}.

Theorem~\ref{partitionmain} gives the partition used above.
For Theorem~\ref{hsintro} the exponent $1/2$ in \eqref{wantedvis}
is replaced by $1-1/h$, and any $h$ varieties set aside at the
same point have a common nonzero tangent vector. The counting
argument uses $s$-tuples in place of pairs. The proofs of both
incidence bounds occupy Sections~\ref{partitionstatement}--\ref{finish}.

Sections~\ref{tangencies}--\ref{other} treat tangencies. For
example, for distinct irreducible curves of bounded degree in
$\C^d$ we obtain the Pach--Sharir exponents under the $s$-point
hypothesis alone (Corollary~\ref{curves}). In higher dimensions
our results require additional local hypotheses.

The applications begin in Section~\ref{applications}. For
instance, if $A$ consists of $N$ real or complex $k$ by $k$
matrices and distinct members have invertible difference, then
\[
       \max\{|A+A|,|AA|\}\gtrsim_k
                N^{75/58}(\log(2N))^{-10/29}.
\]
In Section~\ref{eps} we show which of the applications follow from
the original theorem of Solymosi and Tao. In particular, that
theorem suffices for the exponent $75/58-\varepsilon$ in this
example.

\termhead{Acknowledgments and AI usage.}
The results of this paper were obtained in the course of extensive
discussions with OpenAI's ChatGPT. ChatGPT played a substantial role
in developing the proofs, checking the arguments and examples, and
drafting and revising the manuscript. The author takes responsibility
for the contents of the paper.

\section{A partition theorem}\label{partitionstatement}

We now state the partition theorem used in \eqref{wantedvis}. It
controls how many sets each variety visits and which incidences
can be set aside at the same point.
We make no assumptions on how many varieties can pass through
several points. That hypothesis enters only when we count the
incidences in Section~\ref{counting}.

We allow positive weights $w_p$ and write $w(A)=\sum_{p\in A}w_p$.
For the unweighted version take $w_p=1$. Throughout the proof $h$
is an integer at least two and $\theta=1-1/h$. In the main case
$h=2$ we have $\theta=1/2$.

\begin{theorem}\label{partitionmain}
Let $P\subset\R^N$ be a nonempty finite set with positive weights
$w_p$. Let $\XX$ be a finite family of varieties in $\C^N$,
smooth at their marked points, and let $h\ge2$ be an integer.
For every $\lambda>\max_p w_p$ there are a partition of $P$ into
sets $P_j$ of weight $O_{N,h}(\lambda)$ and subsets $P'_X\subseteq P_X$
such that
\begin{equation}\label{visits}
 |\{j:P_j\cap P'_X\ne\varnothing\}|
       \lesssim_{N,h}\deg(X)\big(1+(w(P)/\lambda)^\theta\big)
       \qquad(X\in\XX).
\end{equation}
If $1\le t\le h$ and $p\in P_{X_i}\setminus P'_{X_i}$ for $1\le i\le t$,
then
\begin{equation}\label{intersection}
                         \bigcap_{i=1}^t T_p X_i\ne\{0\}.
\end{equation}
\end{theorem}

The marks in $P'_X$ are kept and those in $P_X\sm P'_X$ are set
aside. We say $X$ visits $P_j$ if $P'_X\cap P_j\ne\varnothing$.
For $h=2$, \eqref{intersection} says in particular that if two
varieties are transverse at $p$, at least one keeps its mark.
For $h>2$ the common vector may depend on the chosen subfamily.
In the unweighted case take $\lambda=2L$ and split each $P_j$ into
boundedly many sets of size at most $L$, for integer $1\le L\le m$.
This gives \eqref{wantedvis} when $h=2$, after the projection below.
We need all the visit bounds \eqref{visits} for the same partition.
The proof is in Sections~\ref{points}--\ref{finish}.

\termhead{Dependence on the dimension.}
If $\dim X\le k$ for every $X$, the constants in the theorem may
depend just on $k,h$. Indeed, project to dimension
$\max(2k+1,hk)$ if the ambient dimension is larger. Choose the
projection injective on the union of the varieties and $P$, and
on each sum of at most $h$ tangent spaces at a marked point.
This preserves \eqref{intersection}
in both directions.

To see this, write $Z$ for the union of $P$ and the varieties.
The closure of the set of directions $[x-y]$, $x,y\in Z$,
$x\ne y$, has dimension at most $2k$, since the directions are
parametrized by a subset of $Z\times Z$. Thus the projectivized
kernel of a generic projection $\pi$ to the stated dimension
misses this closure. This gives injectivity on $Z$. The sum of
any $h$ of the tangent spaces in question has dimension at most
$hk$. There are only finitely many such sums, so we can require
that $\pi$ be injective on each. In particular, for $t\le h$,
\[
 \pi\left(\bigcap_{j=1}^t T_p X_j\right)
                   =\bigcap_{j=1}^t \pi(T_p X_j).
\]
Indeed, if the images of $v_j\in T_pX_j$ agree then all the
$v_j$ agree. We may choose $\pi$ over $\R$ since the real
matrices are Zariski dense.

We can also require that the center of the projective projection
miss the projective closure of every $X$ at infinity. It follows
that the projection of this closure is finite. In fact a
positive-dimensional projective fiber would meet the center,
which is a hyperplane in the linear space defining the fiber.
Pulling back a generic linear section shows that the degree of
the image is at most $\deg X$. At a marked point the differential
is injective, so $\pi$ restricts to a local analytic embedding.
Since the projection is finite and the point is the only one in
its fiber, this gives the entire germ of the image there. Thus
$\pi(X)$ is smooth at $\pi(p)$ with tangent space $\pi(T_pX)$.

\termhead{Complex points.}
We will also apply the theorem to $P\subset\C^N$. Write a point
as $u+iv$ with $u,v$ real. In the complexification of $\R^{2N}$
the linear change of coordinates
\[
               (u,v)\longmapsto(u+iv,u-iv)
\]
takes a real point to $(p,\bar p)$. Use the inverse image of
$X\times\overline X$ under this change, where the bar conjugates
coefficients. This is irreducible, of dimension $2\dim X$ and
degree at most $(\deg X)^2$. For the degree bound intersect the
two cylinders $X\times\C^N$ and $\C^N\times\overline X$ and
apply B\'ezout. Adjoining free coordinates preserves degree,
as is seen by taking a generic complementary linear section and
eliminating the free coordinates. The tangent spaces in the new
coordinates are
\[
                         T_pX\times\overline{T_pX}.
\]
Their common intersection is nonzero exactly when the original
one is. Thus for complex points we simply replace $\deg X$ by
$(\deg X)^2$ in \eqref{visits}.

\section{Deducing the transverse estimates}\label{counting}

\begin{proof}[Proof of Theorem~\ref{firstthm} from Theorem~\ref{partitionmain}]
Take $h=2$. For $m,n>0$ put
$L=(\Delta^2/(b^2m))^{1/3}$. If $1\le L\le m$, use unit weights
and $\lambda=2L$. Split each set of the partition into boundedly
many sets of size at most $\lfloor L\rfloor$. At most $r$ marks
are set aside at each point by \eqref{intersection}. In each set
$A$ of the partition, count one remaining mark for each variety
visiting $A$. Each further mark gives a distinct pair on that
variety, so by \eqref{twopoints} there are at most $b\binom{|A|}{2}$
further marks. Summing gives
\[
 I\le rm+C_k\Delta\sqrt{m/L}+bmL,
 \qquad \Delta\sqrt{m/L}=bmL=b^{1/3}(m\Delta)^{2/3}.
\]
If $L<1$, use $\lambda=2$ and split into singletons. There are
no pairs, so $I\le rm+C_k\Delta\sqrt m$. If $L>m$, count one
mark per variety on all of $P$ and use pairs for the rest. This
gives $I\le n+bm^2\le n+bmL$. Only this last case uses the term $n$.
\end{proof}

This completes the deduction of Corollary~\ref{STcor}. The
proof of the partition theorem begins in Section~\ref{points}.

\subsection*{Counting the remaining incidences}

In \eqref{introbalance} we counted one mark of each visiting variety
and used pairs of points for the rest. If $s$ points determine a
variety up to bounded multiplicity, we count $s-1$ marks and use
$s$-tuples for the rest. The following weaker hypothesis will suffice, where
$z_+=\max(z,0)$.
\begin{equation}\label{excess}
      \sum_{X\in\XX} (|P_X\cap A|-u)_+\le b|A|^s
                        \qquad(A\subseteq P).
\end{equation}
Here $s>1$ and $u\ge1$ may be real and $b\ge1$. If $s\ge2$
is an integer and any $s$ distinct points are selected together
on at most $b$ varieties, we may take $u=s-1$. Indeed
\[
 \sum_X(|P_X\cap A|-s+1)_+
      \le\sum_X\binom{|P_X\cap A|}{s}\le b\binom{|A|}{s}.
\]
Equivalently \eqref{excess} says that the number of incidences
between $A$ and any subfamily $\Fam$ is at most $u|\Fam|+b|A|^s$.
For one direction sum the excess over $\Fam$, and for the converse
take $\Fam=\{X:|P_X\cap A|>u\}$.

\begin{theorem}[Several tangent spaces]\label{transverse}
Let $P\subset\R^d$ and allow each $X\in\XX$ to have dimension at most $k$ and arbitrary
degree. Assume all selected points are smooth on their respective varieties. Let $h\ge2$ be an integer. Suppose
\eqref{excess} holds and let $\Delta=\sum_X\deg X$. At $p$ let $e_p$ be the largest size of
a subfamily of $\XX_p$ in which every nonempty collection of at most $h$ members has a
nonzero common tangent vector. Put $\theta=1-1/h$. Then
\begin{equation}\label{ht}
 I\le\sum_p e_p+un+
 C_{k,h,s,u}\left(b^\theta m^{s\theta}\Delta^{s-1}\right)^{1/(s-1+\theta)} .
\end{equation}
\end{theorem}
\begin{proof}
For $1\le L\le m$ apply
Theorem~\ref{partitionmain} with unit weights and $\lambda=2L$.
By \eqref{intersection} at most $e_p$ incidences are set aside at $p$. Split the sets of
the partition if necessary so that each has size at most $\lfloor L\rfloor$.
This costs a bounded factor in \eqref{visits}.

On a set $A$ of this partition first allow $u$ incidences per
variety visiting $A$. By \eqref{excess} the remaining number is at most
$b|A|^s$. Since $\sum_A |A|=m$, we obtain
\begin{equation}\label{generaltrade}
       I-\sum_p e_p\lesssim_{k,h}u\Delta(m/L)^\theta+bm L^{s-1}.
\end{equation}
At $L=1$ all sets are singletons and the second term can be
omitted since $u\ge1$. Thus \eqref{generaltrade} holds also for
$0<L<1$ by using singletons. For $L>m$ we have directly from
\eqref{excess}
\[
                       I\le un+bm^s\le un+bmL^{s-1}.
\]
Consequently, after adding $un$ with coefficient one, we may
balance the two terms in \eqref{generaltrade} without any restriction
on $L$. For $m,n>0$ take
\[
          L=\left(\frac{\Delta}{bm^{1-\theta}}\right)^{1/(s-1+\theta)} .
\]
Then $\Delta(m/L)^\theta=bmL^{s-1}$ equals the mixed term of
\eqref{ht} without its constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hsintro}]
Take $u=s-1$ in Theorem~\ref{transverse}.
If $e_p\ge r+1$, we could choose $r+1$ members of a subfamily
attaining $e_p$. By (ii) some $h$ of them would have tangent
spaces with zero common intersection, contradicting the definition
of $e_p$. Thus $e_p\le r$. Since $s-1+\theta=(hs-1)/h$,
substitution in \eqref{ht} gives
\eqref{hsintroeq}.
\end{proof}

For complex points Section~\ref{partitionstatement} gives \eqref{ht}
with $\Delta=\sum_X(\deg X)^2$.

\subsection*{The hypotheses in Theorem~\ref{firstthm}}
For flats, a single intersection condition in Corollary~\ref{flatfirst}
implies both hypotheses. For varieties the distinction matters.
The line $y=0$ meets $y=x(x-1)$ twice and is transverse at both
points. It meets $y=x^2$ only once and is tangent there.

The parameter $r$ occurs only in the linear term. To see the
use of this, regard $\R^4$ as the space of real
two by two matrices. For lines $U,V$ through zero in $\R^2$ let
$X_U$ consist of matrices with columns in $U$, and $Y_V$ of
matrices with rows in $V$. Each is a two-plane. Two distinct
members of the first family meet only at zero, as do two distinct
members of the second. But every $X_U$ meets every $Y_V$ in a
line. For finite lists of distinct $U$ and distinct $V$,
\eqref{flat} applies with $r=b=2$. The same is true if we translate
each plane arbitrarily. One member may have arbitrarily many
nontransverse partners at the same point.

Neither of the two assumptions is redundant for the stated bound.
For the two-point condition take the curves $y=a x(x-1)$ for $n$
distinct nonzero values of $a$, and the points $(0,0),(1,0)$.
Here $r=1$, $b=n$, $\Delta=2n$ and $I=2n$, so even the power $1/3$ of $b$
in \eqref{first} cannot be decreased with the other terms fixed.
For the term $rm$ take $r$ distinct planes containing the same
line and let $m$ tend to infinity on that line. For fixed $r$ and
$b=r$, the left side is $rm$ and the mixed term is $O_r(m^{2/3})$.

\subsection*{Two consequences for flats}
Let $P_t$ be the points incident to at least $t$ flats of a family
as in Corollary~\ref{flatfirst}. For $t\ge2$,
\begin{equation}\label{rich}
                    |P_t|\lesssim_k \frac{n^2}{t^3}+\frac nt .
\end{equation}
Indeed $P_t$ is finite and
$(t-1)|P_t|\le n+C_k(|P_t|n)^{2/3}$. Either term on the right
accounts for at least half the left side. The same proof with the
roles reversed bounds the number of flats of this family containing
at least $t$ of $m$ given points by $O_k(m^2/t^3+m/t)$. The coefficient one
on the linear terms lets us start at $t=2$.

For example, let $\mathcal G$ be a family of affine maps
$\R^k\to\R^k$ such that the equation $f(x)=g(x)$
has at most one solution whenever $f,g\in\mathcal G$ are distinct. Let $A,B\subset\R^k$
be finite. Apply the
last estimate to $A\times B$ and the graphs of the maps to get
\[
 |\{g\in\mathcal G:|\{a\in A:g(a)\in B\}|\ge t\}|
 \lesssim_k \frac{|A|^2|B|^2}{t^3}+\frac{|A||B|}{t}.
\]
It suffices in this argument to consider any finite subfamily.
For $A=B$ and invertible maps this gives the estimate of
\cite[Corollary 2.11]{ST} without the $\varepsilon$.

For a second example let $\mathbb H$ denote the quaternions.
The graphs $y=ax+b$ in $\mathbb H^2$, together with the vertical
lines, are real four-flats in $\R^8$. Subtracting two equations
gives at most one common point unless they agree. Thus
\eqref{flatbasic} holds for quaternionic lines, and \eqref{rich} holds
for their rich points. The same observation applies to the
graphs of left multiplications followed by translations in any
fixed finite-dimensional real algebra without zero divisors.
It uses only the injectivity of multiplication by a nonzero
element.

\termhead{A formulation without global defining equations.}
For \eqref{first} one can also assign to each selected pair $(p,X)$ a smooth real manifold
germ of dimension $k_X\le k$ through $p$. Use its ordinary tangent space. Suppose the
dimension of the restrictions of real polynomials of degree at most $t$ to all the germs
of $X$ together is at most $b_X(t+1)^{k_X}$ for $t\ge1$, with $b_X\ge1$. Then \eqref{first}
holds with $\Delta=\sum_X b_X$. To verify this, use a generic projection injective
on the finite set of points
and on each sum of two tangent spaces there. Shrink the germs so
that these projections are local embeddings. Polynomial restriction ranks cannot
increase under a linear projection. Complexify the real tangent spaces. In
Proposition~\ref{ranktheorem} the only properties of a variety used to count independent
restrictions are \eqref{hilbert} and the vanishing of the initial Taylor term on the
tangent space. The latter holds by substitution along smooth curves with any prescribed
tangent vector, and hence on the complexified tangent space. The former is replaced by
the given rank bound. All remaining steps use just the finite point sets. This proves
the assertion.

\section{Point sets and polynomial ranks}\label{points}
We begin the proof of Theorem~\ref{partitionmain}. We choose
the degrees here, the orders of vanishing in Section~\ref{allocation},
and the incidences to set aside in Section~\ref{transfer}.
The construction of the partition is in Section~\ref{finish}.

Fix $N,h$ and the scale $\lambda$. If many points lie on one line, vanishing there imposes
few independent conditions on polynomials of small degree. We can increase the
degree on that line while
keeping it small elsewhere. For this purpose we use the rank of
polynomial evaluation on arbitrary subsets of the point set.

Let $\PP_N(t)$ consist of the complex polynomials in $N$
variables of total degree at most $t$. Write $h_A(t)$ for the rank of their evaluation
on $A$. Equivalently $h_A(t)$ is the dimension of the span of the evaluation
functionals at points of $A$ in the dual of $\PP_N(t)$. We use
the same notation for arbitrary ambient dimensions and algebraic sets.
For real points the evaluation rank is the same over $\R$ or $\C$. We will use
\begin{equation}\label{dilate}
 h_A(u)\lesssim_N (u/t)^N h_A(t)\qquad(1\le t\le u).
\end{equation}
Indeed the exponent vectors of degree at most $u$ are covered by $O_N((u/t)^N)$ boxes of
side $\lfloor t/N\rfloor+1$. The monomials in each are multiples of one monomial by
monomials of degree at most $t$.

At degree $t$ we would like $w(A)\le\lambda h_A(t)$ on every
subset. If this fails we put the points with the largest excess
$w(A)-\lambda h_A(t)$ aside and double the degree on them. To
bound the sum of the ranks we use the fact that on such a subset
the rank must have grown by a fixed factor in the last doubling.

\begin{lemma}\label{contraction}
Suppose that at degree $2t$, $t\ge1$, the evaluation at every point of a finite set $A$
is a linear combination of evaluations at its other points. Then
\[
 h_A(t)\le \tfrac23 h_A(2t).
\]
\end{lemma}
\begin{proof}
Start with $B=\varnothing$. As long as points remain, consider their degree-$2t$
evaluations modulo the span of those on $B$. They still have the given dependence
property, by projection. Take a minimal dependent subset $C$ of these vectors,
identifying it with its points, and put $l=|C|$. Adding $C$ to $B$ increases the
degree-$2t$ rank by $l-1$.

The increase in the degree-$t$ rank equals the dimension of the space $V$ of
restrictions to $C$ of degree-$t$ polynomials vanishing on $B$. There is a relation
modulo the span on $B$ with coefficients $c_p\ne0$ for all $p\in C$. Applying it to
products of two such polynomials gives
\[
 \sum_{p\in C}c_p v_p w_p=0 \qquad(v,w\in V).
\]
Since all $c_p$ are nonzero, the bilinear form on $\C^C$ is
nondegenerate. Thus $V\subseteq V^\perp$ and $2\dim V\le l$.
For $l=1$ this gives $\dim V=0$, and for $l\ge3$ we have
$\lfloor l/2\rfloor\le 2(l-1)/3$.

For $l=2$ write $C=\{p,q\}$. If $Q$ has degree at most $t$
and vanishes on $B$, choose an affine linear function $g$ with
$g(p)=1$ and $g(q)=0$. Applying the relation to $gQ$, of degree
at most $t+1\le2t$, gives $c_pQ(p)=0$. Interchanging the points
gives $Q(q)=0$, so $V=0$ in this case as well. In all cases the
increase at degree $t$ is at most $2/3$ of the increase at
degree $2t$. Adjoin $C$ to $B$ and sum until $B=A$.
\end{proof}

\begin{lemma}\label{layers}
Let $E\subset\R^N$ be finite with positive weights $w_p$, $v=w(E)$ and $\max_p
w_p<\lambda\le v$. There is a partition into sets $E_i$ with $T_i=2^i$, $i\ge0$, only
finitely many nonempty, such that
\begin{align}
 w(A)&\le\lambda h_A(T_i) \quad(A\subset E_i),\label{spread}\\
 \sum_i h_{E_i}(T_i)&\lesssim_N v/\lambda .\label{total}
\end{align}
For each $p\in E_i$ there is a polynomial of degree at most $T_i$ nonzero at $p$ and
zero on all $E_j$ for $j>i$.
\end{lemma}
\begin{proof}
Put $R_0=E$. Choose $R_{i+1}\subset R_i$ maximizing
\[
 w(A)-\lambda h_A(T_i)\qquad(A\subset R_i)
\]
and put $E_i=R_i\sm R_{i+1}$. Eventually evaluations at all points of $E$ are
independent, so the process stops. Comparing with $R_{i+1}\cup A$ for $A\subset E_i$ gives
\[
 w(A)\le\lambda\big(h_{R_{i+1}\cup A}(T_i)-h_{R_{i+1}}(T_i)\big).
\]
The difference of the two ranks is at most $h_A(T_i)$, proving
\eqref{spread}. If $A=\{p\}$, the difference is positive since
$w_p>0$. Thus evaluation at $p$ is outside the span of the
evaluations on $R_{i+1}$. Equivalently there is a polynomial
of degree at most $T_i$ vanishing on $R_{i+1}$ and nonzero at
$p$. This gives the last assertion since $R_{i+1}=\bigcup_{j>i}E_j$.

For $i\ge1$ put $b_i=h_{R_i}(T_{i-1})$. Comparing the maximizer
$R_i$ at degree $T_{i-1}$ with $R_{i+1}$ gives
\[
 b_i\le w(E_i)/\lambda + h_{R_{i+1}}(T_{i-1}).
\]
No single point of $R_{i+1}$ can be removed so as to lower its rank at $T_i$, since that
would increase the maximized quantity by $\lambda-w_p>0$. Lemma~\ref{contraction}
applied to $R_{i+1}$ with $t=T_{i-1}$ therefore gives
\[
 b_i\le w(E_i)/\lambda+\tfrac23 b_{i+1}.
\]
Summing in $i\ge1$ gives $\sum_{i\ge1} b_i\le 3v/\lambda$.
By \eqref{dilate},
$h_{E_i}(T_i)\le h_{R_i}(2T_{i-1})\lesssim_N b_i$ for $i\ge1$.
Since $h_{E_0}(1)\le N+1$ and $v\ge\lambda$, this proves
\eqref{total}.
\end{proof}

\section{Choosing the orders of vanishing}\label{allocation}
For the next two sections we work with a single space of
polynomials of degree at most $D$. If the points of a set $A$ have
been assigned a smaller degree $T$, the number of independent
conditions on a polynomial of degree $D$ can be much larger than
$h_A(T)$. For instance, $D+1$ points on a line impose $D+1$
conditions, whereas $h_A(T)=T+1$. On the line we can instead
record about $D/T$ derivatives at each of $O(T)$ points. The next lemma makes this
precise for an arbitrary finite set.
The order matters because later we want a point with a large
order of vanishing to use only samples with at least that order.

Write the Taylor expansion of $Q$ at $p$ as
\[
             Q(p+x)=\sum_{a\ge0}[Q]_{p,a}(x),
\]
where $[Q]_{p,a}$ is homogeneous of degree $a$. We write
$\ord_p Q$ for the least $a$ such that $[Q]_{p,a}\ne0$ and set
$\ord_p0=\infty$. By the jet of length $L$ at $p$ we mean the
terms of orders $0,\ldots,L-1$. When taking spans of jets we
regard the coefficients of these terms as linear functionals on
the space of polynomials.

\begin{lemma}\label{sample}
Let $A\subset\R^N$ be a finite ordered set, $D=LT$ with $L,T$ positive integers. There
is a subset $S\subset A$ of cardinality $O_N(h_A(T))$ such that for every $p\in A$,
evaluation at $p$ on $\PP_N(D)$ is a linear combination of jets of length $L$ at points
of $S$ no later than $p$.
\end{lemma}
\begin{proof}
Consider the points in the given order, starting with
$S=\varnothing$. Adjoin $p$ to $S$ if evaluation at $p$ on
$\PP_N(D)$ is outside the span of the jets of length $L$ at
the points already in $S$. This gives the required spanning
property. We estimate $|S|$ by computing the rank of the map
\[
  Q\longmapsto \big([Q]_{p,a}\big)_{p\in A,\,0\le a<L},
             \qquad Q\in\PP_N(D+L),
\]
in two ways.

For each $p$ adjoined to $S$ there is a polynomial $Q_p$ of
degree at most $D$ with $Q_p(p)=1$ and zero jet of length $L$
at every earlier point of $S$. This follows directly from the
choice of $p$ by linear algebra. The polynomials
\[
               (x-p)^\gamma Q_p(x),\qquad |\gamma|<L,
\]
still have zero jets at the earlier points. At $p$ their lowest
terms are the distinct monomials $x^\gamma$ in the Taylor
variables. Thus their jets at $p$ are independent. Taking the
first point with a nonzero coefficient in any relation shows
that all these jets, considered on $A$, are independent as $p$
ranges over $S$. This gives a lower bound
$|S|\binom{L+N-1}{N}$ for the rank.

For the upper bound order the monomials first by total degree
and then lexicographically. Retain a monomial if its values on
$A$ are independent of the values of all earlier monomials.
There are $h_A(T+1)$ retained monomials of degree at most $T+1$.

Suppose $x^\beta$ is not retained. There is a polynomial $Q$
vanishing on $A$ with leading term $x^\beta$. For any
$\gamma\in\{0,\ldots,L-1\}^N$ the polynomial $x^\gamma Q^L$
has zero jets of length $L$ throughout $A$ and leading term
$x^{L\beta+\gamma}$. Hence the jets of this monomial are a linear
combination of earlier jets. Every monomial of degree at most $D+L$ has a unique
expression $x^{L\beta+\gamma}$ with $0\le\gamma_j<L$ and
$|\beta|\le T+1$. By the preceding argument we need only count
those with $x^\beta$ retained. Allowing all $L^N$ choices of
$\gamma$ for each such $\beta$ gives
\[
 |S|\binom{L+N-1}{N}\le L^N h_A(T+1)\lesssim_N L^N h_A(T),
\]
where the last inequality follows from \eqref{dilate}.
\end{proof}

Let $E$ be a nonempty finite set partitioned into nonempty $E_i$ with degrees $T_i$
distinct powers of two. Put
\[
 D=\max_i T_i,\qquad L_p=L_i=D/T_i\quad(p\in E_i),\qquad
 H=\sum_i h_{E_i}(T_i).
\]
We next choose orders of vanishing at the points of $E$. We
explain first the reason for the normalization $D^N/H$ which
occurs below. Suppose that the evaluations on each $E_i$ were
independent at degree $T_i$. Then $H=|E|$, and $D^N/H$ is
comparable to the dimension of $\PP_N(D)$ divided by the number
of points. In general $|E|$ can be much larger than $H$. We will
obtain a lower bound of order $D^N/H$ at \emph{every} point.
This is possible because the spaces we count at different points
need not be independent. We will use independence only on certain
subsets chosen separately for each variety in Section~\ref{transfer}.

Let $\alpha=(\alpha_p)_{p\in E}$ be a vector of nonnegative
integers. Following the ordering of derivative conditions in
Tidor, Yu and Zhao \cite{TYZ}, order the pairs $(p,r)$,
$r\ge0$, by increasing $r-\alpha_p$. Consider the condition
$[Q]_{p,r}=0$. If all conditions with strictly smaller
$r-\alpha_p$ have been imposed, then
\[
             \ord_q Q\ge r-\alpha_p+\alpha_q\qquad(q\in E).
\]
Indeed $[Q]_{q,a}$ has already been required to vanish for
every $0\le a<r-\alpha_p+\alpha_q$.

We relax this requirement at points other than $p$. Let
$U_{p,r}(\alpha)$ be the space of homogeneous terms $[Q]_{p,r}$
as $Q$ ranges over $\PP_N(D)$ subject to
\begin{equation}\label{relaxed}
 \ord_p Q\ge r,\qquad
 \ord_q Q\ge r-\alpha_p+\alpha_q-L_p\quad(q\ne p,\ q\in E).
\end{equation}
A nonpositive lower bound imposes no condition. Thus the number
of additional independent conditions imposed by $[Q]_{p,r}=0$
on this space of $Q$ is $\dim U_{p,r}(\alpha)$. Put
\[
 M_p(\alpha):=\sum_{0\le r<\alpha_p+L_p}\dim U_{p,r}(\alpha).
\]
The same $L_p$ occurs in the range of summation and in
\eqref{relaxed}. In the proof we will recover derivatives at
other points from the derivatives at $p$ using Lemma~\ref{sample}.
This requires up to $L_p-1$ additional orders at $p$. The
remaining order accounts for increasing $\alpha_p$ by one.

\pdfbookmark[2]{Simultaneous choice of vanishing orders}{bmallocationprop}
\begin{prop}\label{allocationprop}
For some $c_N>0$ there are integers $0\le\alpha_p\le D$ such that
\begin{equation}\label{lower}
                 M_p(\alpha)\ge c_N D^N/H\qquad(p\in E).
\end{equation}
\end{prop}

\begin{proof}
Start with $\alpha=0$. If \eqref{lower} fails at some $p$,
increase $\alpha_p$ by one, leaving the other entries unchanged.
We claim that after any number of such operations there is a
nonzero $Q\in\PP_N(D)$ satisfying
\begin{equation}\label{all}
                  \ord_p Q\ge\alpha_p\qquad(p\in E).
\end{equation}
This suffices. Indeed \eqref{all} implies $\alpha_p\le D$ for
every $p$, so after at most $D|E|$ increases the procedure
terminates.

To prove the claim we fix the current orders and estimate the
codimension of the space in \eqref{all}. We will impose a
slightly stronger set of conditions at $O_N(H)$ points.
For each of these points we estimate the number of independent
conditions using the failure of \eqref{lower} just before the
last increase at that point.

\termhead{The sample at a fixed stage.}
For $\alpha_p>0$ let $\alpha^{(p)}$ denote the vector just
before the last increase at $p$. Thus
\[
 \alpha^{(p)}_p=\alpha_p-1,\quad
 \alpha^{(p)}_q\le\alpha_q,\quad
 M_p(\alpha^{(p)})< c_N D^N/H .
\]

In each $E_i$ order the points with positive $\alpha_p$ by
decreasing $\alpha_p$, breaking ties arbitrarily. Apply
Lemma~\ref{sample} to this ordered subset of $E_i$ with $L=L_i$
and $T=T_i$, obtaining $S_i$. Put $S=\bigcup_i S_i$. Then
\[
                   |S|\lesssim_N\sum_i h_{E_i}(T_i)=H.
\]
Suppose $q\in E_i$ and $\alpha_q>0$. For each multi-index $\nu$
of order $a$, apply the spanning assertion of Lemma~\ref{sample}
to $\partial^\nu Q$. Its value at $q$ is determined by
\[
 \partial^{\nu+\gamma}Q(p),\qquad
       p\in S_i,\quad \alpha_p\ge\alpha_q,\quad |\gamma|<L_i.
\]
Here we used that $p$ is no later than $q$ in the chosen ordering.
Thus $[Q]_{q,a}$ is determined by Taylor terms of orders $a$
through $a+L_i-1$ at these points. In particular to obtain
\eqref{all} it suffices to impose $\ord_p Q\ge\beta_p$ on $S$,
where
\[
                       \beta_p:=\alpha_p+L_p-1.
\]

\termhead{Counting independent conditions.}
Impose $[Q]_{p,r}=0$ for $p\in S$ and $0\le r<\beta_p$ in
increasing order of $r-\beta_p$, breaking ties arbitrarily.
We need the preceding observation also when only some of the
conditions have been imposed. More precisely, for an integer
$t\le0$, once the conditions with $r-\beta_p<t$ have been
imposed, we have
\begin{equation}\label{past}
                    \ord_q Q\ge\alpha_q+t\qquad(q\in E).
\end{equation}
To verify this let $q\in E_i$ and $0\le a<\alpha_q+t$.
For each $p\in S_i$ used to recover $[Q]_{q,a}$,
\[
        a+L_i-1<\alpha_q+t+L_i-1
              \le\alpha_p+t+L_i-1=\beta_p+t.
\]
The required terms at $p$ therefore vanish. This proves
\eqref{past}, and taking $t=0$ gives \eqref{all}.

Now consider a single condition $(p,r)$ and put $t=r-\beta_p$.
The terms of order less than $r$ at $p$ already vanish.
For $q\ne p$, by \eqref{past} we have
\[
 \ord_q Q\ge t+\alpha_q
        =r-\alpha^{(p)}_p+\alpha_q-L_p
        \ge r-\alpha^{(p)}_p+\alpha^{(p)}_q-L_p .
\]
Consequently, on the space of polynomials satisfying the preceding
conditions the image of $Q\mapsto[Q]_{p,r}$ is contained in
$U_{p,r}(\alpha^{(p)})$. Imposing the condition decreases the
dimension by at most the dimension of this image. Since
$\beta_p=\alpha^{(p)}_p+L_p$, summing first in $r$ and then in
$p$ bounds the total codimension by
\[
 \sum_{p\in S}\sum_{0\le r<\beta_p}\dim U_{p,r}(\alpha^{(p)})
   =\sum_{p\in S}M_p(\alpha^{(p)})
   \le |S|c_N D^N/H\lesssim_N c_N D^N.
\]
The estimate at $p$ uses only the last increase at $p$, regardless
of the number of preceding increases. Choosing $c_N$ sufficiently
small makes this less than $\binom{D+N}{N}=\dim\PP_N(D)$.
This proves the claim.
\end{proof}

\section{Tangent spaces and ranks on a variety}\label{transfer}
We now explain the role of transversality. At $p$ the spaces
$U_{p,r}$ together form a polynomial space $U_p$ closed under
differentiation. Its dimension is large by Proposition~\ref{allocationprop}.
We first relate its dimension to the dimensions of its
restrictions to the tangent spaces at $p$.

Consider first the coordinate axes in $\C^2$ and suppose $U_p$
is spanned by monomials. If $x^ay^b$ belongs to $U_p$, so do
$x^a$ and $y^b$ by differentiation. Hence
\[
    \dim U_p\le \dim(U_p|_{\{y=0\}})\dim(U_p|_{\{x=0\}}).
\]
The same argument works with leading monomials. The next lemma
allows several subspaces, and divides each dimension by the
number of monomials of degree at most $D$ in each variable.

\begin{lemma}\label{product}
Let $U\ne0$ be a space of complex polynomials in $N$ variables of degrees at most $D$,
closed under all partial derivatives. Let $T_1,\ldots,T_t\subset\C^N$ be linear
subspaces of dimensions $k_1,\ldots,k_t$ with zero common intersection. Then
\begin{equation}\label{lw}
 \left(\frac{\dim U}{(D+1)^N}\right)^{t-1}
 \le\prod_{j=1}^t\frac{\dim(U|_{T_j})}{(D+1)^{k_j}} .
\end{equation}
\end{lemma}
\begin{proof}
Since $\bigcap_j T_j=\{0\}$, the annihilators of the $T_j$
span the dual space. Choose a basis from their union and use
these linear forms as coordinates. Assign each basis element
to one $j$ for which it vanishes on $T_j$. This partitions the
coordinates into sets $J_1,\ldots,J_t$, some possibly empty.
Let $V_j$ be the coordinate subspace obtained by setting the
coordinates in $J_j$ equal to zero. We have $T_j\subseteq V_j$.

Fix a monomial order. Let $A$ be the set of exponents of leading
monomials of nonzero elements of $U$. Row reduction in the
monomial basis gives $|A|=\dim U$. Denote by $\pi_j$ the
projection deleting the coordinates in $J_j$. We claim that
\[
                  |\pi_j A|\le \dim(U|_{V_j}).
\]
Indeed, choose $Q\in U$ with leading monomial $x^\beta$.
Differentiate $\beta_i$ times in each variable $x_i$ with
$i\in J_j$, and restrict to $V_j$. The only monomials of $Q$
which survive are those whose exponents agree with $\beta$ on
$J_j$. They have a common factor in these variables, so deleting
it preserves their order. In particular the resulting polynomial
has leading monomial $x^{\pi_j\beta}$. It belongs to $U|_{V_j}$
since differentiation in any of the new coordinates is a linear
combination of the original partial derivatives. Choosing one
such polynomial for each distinct $\pi_j\beta$ proves the claim.

The discrete Loomis--Whitney inequality gives
$|A|^{t-1}\le\prod_j|\pi_j A|$. Here is a short proof. The
case $t=1$ is immediate. For $t\ge2$ fix the last block at
$z$ and call the corresponding nonempty subset $A_z$, summing only
over values that occur. Since
$|A_z|\le|\pi_t A|$, induction on the other $t-1$ blocks gives
\[
 |A|=\sum_z|A_z|
   \le |\pi_t A|^{1/(t-1)}
           \sum_z\prod_{j<t}|\pi_j A_z|^{1/(t-1)}
   \le \prod_{j=1}^t|\pi_j A|^{1/(t-1)}
\]
by H\"older. For $j<t$ the projection retains the last block,
so $\sum_z|\pi_j A_z|=|\pi_j A|$.

Finally expand a polynomial on $V_j$ in directions complementary to $T_j$ inside $V_j$.
Every coefficient polynomial on $T_j$ is the restriction of a directional derivative, up
to a scalar. Thus
\[
 \dim(U|_{V_j})\le (D+1)^{\dim V_j-k_j}\dim(U|_{T_j}).
\]
Since $\sum_j\dim V_j=(t-1)N$, these estimates prove \eqref{lw}.
\end{proof}

\begin{samepage}
\pdfbookmark[2]{The rank bound on a variety}{bmranktheorem}
\begin{prop}\label{ranktheorem}
In the setting of Theorem~\ref{partitionmain}, let $E\subset P$ be nonempty and
partitioned into nonempty sets $E_i$ with strictly increasing dyadic degrees $T_i$.
Suppose for each $p\in E_i$ some polynomial of degree at most $T_i$ is nonzero at $p$
and zero on every later $E_j$. Write $H=\sum_i h_{E_i}(T_i)$. One can set aside selected
incidences satisfying \eqref{intersection} at each point so that, for the remaining marked
points $E_{Xi}$ of each $X$ on $E_i$,
\begin{equation}\label{target}
 \sum_i h_{E_{Xi}}(T_i)\lesssim_{N,h}\deg(X)H^{1-1/h}.
\end{equation}
\end{prop}
\end{samepage}

\begin{proof}
Put $\theta=1-1/h$. We will assign a space of polynomials to
each $p$. For an incidence at $p$ we compare the dimension of
its restriction to $T_pX$ with $(D+1)^{\dim X}H^{-\theta}$.
Lemma~\ref{product} shows that the incidences below a sufficiently
small multiple of this threshold can be set aside. For the rest,
the problem is to add the dimensions at different points without
exceeding the dimension of a single space of polynomials on $X$.

Use Proposition~\ref{allocationprop} and retain its notation. Put
\[
 U_p=\bigoplus_{0\le r<\alpha_p+L_p}U_{p,r}(\alpha).
\]
This is a graded space of dimension $M_p(\alpha)$ closed under partial derivatives.
Indeed differentiate a polynomial in \eqref{relaxed}. Its order falls by at most one at every
point, and its term of order $r-1$ at $p$ is the corresponding derivative of its term of
order $r$. The derivative of a constant is zero.

Write $k_X=\dim X$ and $M^X_p=\dim(U_p|_{T_pX})$. Set aside the incidence at $p$ when
\[
 M^X_p<\eta (D+1)^{k_X}H^{-(1-1/h)}
\]
for a sufficiently small $\eta>0$ depending only on $N,h$. Suppose $t\le h$ objects set
aside at a point had zero common tangent intersection. By \eqref{lower} and \eqref{lw},
\[
 (c_N 2^{-N}/H)^{t-1}
 \le \prod_{j=1}^t \frac{M^{X_j}_p}{(D+1)^{k_{X_j}}}
 <\eta^t H^{-t(1-1/h)}.
\]
Since $t(1-1/h)\ge t-1$ and $H\ge1$, this is impossible. This argument includes $t=1$.

\termhead{Adding the ranks on one variety.}
Fix $X$. We want a set $B$ whose size is the left side of \eqref{target}.
To use the vanishing orders on $B$ we need a polynomial separating
each $p\in B\cap E_i$ from \emph{all} the other points of $B$ in degree
$O(T_i)$, even when $T_i\ll D$.

For each $i$ choose $B_i\subseteq E_{Xi}$ such that the
evaluations at $B_i$ form a basis for the span of the evaluations
at $E_{Xi}$ on $\PP_N(T_i)$. Then arbitrary values on $B_i$ can
be interpolated in degree $T_i$, and
\[
        B:=\bigcup_i B_i,\qquad |B|=\sum_i h_{E_{Xi}}(T_i).
\]
Fix $p\in B_i$. We claim there is a polynomial $G_p$ of degree
at most $4T_i$ which is one at $p$ and zero on $B\sm\{p\}$.

By interpolation we can separate $p$ from $B_i\sm\{p\}$ in
degree $T_i$. By hypothesis a single polynomial of degree at most
$T_i$ separates $p$ from the union of the later sets. For each
$j<i$ with $B_j\ne\varnothing$ we need a polynomial of degree
at most $T_j+1$ vanishing on $B_j$ but nonzero at $p$. To see
that one exists, choose polynomials $l_z$ of degree at most
$T_j$ with $l_z(z')=\mathbf 1_{\{z\}}(z')$ for $z,z'\in B_j$.
The polynomials
\[
  1-\sum_{z\in B_j} l_z(x),\qquad
  l_z(x)(x_\nu-z_\nu)\quad(z\in B_j,\ 1\le\nu\le N)
\]
have common zero set exactly $B_j$. Indeed, at any common zero
$x$ the first equation implies $l_z(x)\ne0$ for some $z$,
and the remaining equations then give $x=z$. Since $p\notin B_j$
one of these polynomials is nonzero at $p$. Multiplying the
chosen factors and normalizing at $p$ gives $G_p$. Its degree is
at most
\[
              2T_i+\sum_{j<i}(T_j+1)
                \le 2T_i+2\sum_{j<i}T_j\le4T_i,
\]
since the $T_j$ are distinct increasing powers of two.

To see why this degree suffices, recall that \eqref{relaxed} leaves
a margin of $L_p$ orders at all other points. We restore those
orders by multiplying by $G_p^{L_p}$, at a cost in degree of at
most $4T_iL_p=4D$. One further factor will handle ties.

Order the pairs $(p,r)$ with $p\in B$, $0\le r<\alpha_p+L_p$, by increasing
$r-\alpha_p$, breaking ties arbitrarily. For each pair choose polynomials $Q$ in
\eqref{relaxed} for a basis of $U_{p,r}(\alpha)|_{T_pX}$ and form
\begin{equation}\label{cost}
 QG_p^{\,L_p+1}.
\end{equation}
The degrees are at most $D+4T_i(L_p+1)\le9D$. The order-$r$ term at $p$ is unchanged
and all lower terms vanish there. At every $q\in B\sm\{p\}$ the order is at least
$r-\alpha_p+\alpha_q+1$. In particular if $(q,a)$ precedes $(p,r)$ with $q\ne p$, then
\[
                 a\le r-\alpha_p+\alpha_q
                         <\ord_q(QG_p^{\,L_p+1}).
\]
The extra factor $G_p$ gives the strict inequality even when
$a-\alpha_q=r-\alpha_p$. If $q=p$, then $a<r$ and we have
the same vanishing.

We claim that the restrictions to $X$ of all the polynomials
in \eqref{cost} are linearly independent. Let $F$ be a nontrivial
linear combination and choose the first pair $(p,r)$ for which
some coefficient is nonzero. Every polynomial corresponding to
a later pair vanishes at $p$ to order at least $r+1$.
Thus $\ord_p F\ge r$ and $[F]_{p,r}|_{T_pX}$ is a nontrivial
linear combination of the basis chosen at $(p,r)$. Choose
$v\in T_pX$ where this restriction is nonzero. Since $p$ is
smooth on $X$ there is a local analytic curve $\gamma$ on $X$
with $\gamma(t)=p+tv+O(t^2)$. It follows that
\[
          F(\gamma(t))=t^r[F]_{p,r}(v)+O(t^{r+1}),
\]
so $F$ does not vanish identically on $X$. This proves the claim.
Since the restrictions of homogeneous terms of different degrees
to a linear space are independent across degrees, the number of
polynomials just constructed is precisely $\sum_{p\in B}M^X_p$.

For completeness, a variety of dimension $k$ and degree $e$ satisfies
\begin{equation}\label{hilbert}
 h_X(t)\le e(t+1)^k .
\end{equation}
Choose $h_X(t)$ independent point evaluations on $X$ in degree $t$. As in the
construction of the earlier factors, the polynomials of degree at most $t+1$ vanishing
at those points have no other common zero. Intersect $X$ successively with $k$ such
hypersurfaces, choosing each to avoid containing any positive-dimensional component of
the preceding intersection. This is possible over $\C$ since the common zero set is
finite. The resulting finite set contains the chosen points and has size at most
$e(t+1)^k$ by B\'ezout's inequality.

Thus with $k=k_X$ for this object, independence and \eqref{hilbert} give
\[
 |B|\eta (D+1)^k H^{-(1-1/h)}
 \le\sum_{p\in B} M^X_p
 \le h_X(9D)\le\deg(X)(9D+1)^k.
\]
Since $|B|=\sum_i h_{E_{Xi}}(T_i)$, this proves \eqref{target}.
\end{proof}

\section{Construction of the partition}\label{finish}
We have bounded the ranks of the remaining marks of each variety.
It remains to partition the points. We use rank in
two ways. A small rank on the zero set gives small weight there
by \eqref{spread}. A small rank on the marks of $X$ bounds the
number of open cells they meet. We prove these facts in turn.

\begin{lemma}\label{partition}
Let $E\subset\R^N$ be finite with positive weights $w_p$, $T\ge1$ an integer and $0<K\le
T^N$. There is a nonzero real polynomial $f$ of degree $O_N(T)$ such that
\begin{equation}\label{pcap}
 w(E\cap\Omega)\lesssim_N w(E)/K,\qquad
 h_{E\cap Z(f)}(T)\lesssim_N K
\end{equation}
for every component $\Omega$ of $\R^N\sm Z(f)$.
\end{lemma}
\begin{proof}
For $K<2$ take $f=1$. We choose the spaces of bisecting
polynomials generically \emph{before} applying the ham sandwich
theorem. A bisector in an $(s+1)$-dimensional generic space can
vanish only on a subset of rank at most $s$ at its own degree.
We choose the degrees so that the corresponding bounds at degree
$T$ sum to $O_N(K)$.

For $K\ge2$ make $\lfloor\log_2 K\rfloor$ simultaneous bisections as
in polynomial partitioning \cite{GK}. At step $j$, starting with $j=0$, there are at
most $s=2^j$ strict sign classes. At this step work at degree
\[
 u=\left\lceil C_N T(s/K)^{1/(2N)}\right\rceil .
\]
Since $K\le T^N$ and $s\le K$, $u^N\ge C_N^N\sqrt{sK}\ge C_N^N s$. Thus the space of
real polynomials of degree at most $u$ has dimension at least $s+1$ for sufficiently
large $C_N$. Choose a generic real subspace $W$ of dimension
$s+1$ in this space. We can arrange that restriction to $E'$ is
injective on $W$ for \emph{every} $E'\subseteq E$ with
$h_{E'}(u)\ge s+1$. Indeed, for each such $E'$ we can find
$s+1$ polynomials with independent restrictions to $E'$. Thus a
corresponding minor is a nonzero polynomial in the coefficients
of a basis of $W$. There are only finitely many $E'$.

By the ham sandwich theorem there is a nonzero $g_j\in W$ such
that at most half the weight of each sign class is on either
strict side of $Z(g_j)$. To apply the theorem, map each point
to the vector of values of a basis of $W$ and bisect the at most
$s$ measures in $\R^{s+1}$ by a hyperplane through the origin.
For point masses this follows by smoothing the measures and
taking a limit of unit normals. With compactly supported smoothings, each point strictly on one side of the limiting hyperplane
contributes its full mass to that same side of the approximating
hyperplanes for all sufficiently small radii.

Put $A_j=E\cap Z(g_j)$. Since $g_j$ is nonzero in $W$ but
vanishes on $A_j$, the choice of $W$ gives $h_{A_j}(u)\le s$.
Consequently
\[
 h_{A_j}(T)\lesssim_N \max\{1,(T/u)^N\}s\lesssim_N\sqrt{sK}
\]
by \eqref{dilate} and the choice of $u$. Let
$l=\lfloor\log_2 K\rfloor$ and $f=\prod_{j=0}^{l-1}g_j$.
The degree is $O_N(T)$ by summing the geometric series for the
degrees. Also
\[
 h_{E\cap Z(f)}(T)\le\sum_{j<l} h_{A_j}(T)
       \lesssim_N\sum_{j<l}\sqrt{2^jK}\lesssim K.
\]
Each connected component of the complement of $Z(f)$ has a
fixed list of strict signs, so its weight is at most
$2^{-l}w(E)\le 2w(E)/K$.
\end{proof}

\begin{lemma}\label{vis}
Let $E$ be a finite subset of $\R^b$ and let $f$ be a real polynomial of degree at most
$CD$, with $D\ge1$ an integer. At most $O_{b,C}(h_E(D))$ connected components of
$\R^b\sm Z(f)$ meet $E$.
\end{lemma}
\begin{proof}
We can assume $E$ is nonempty and the polynomial is nonconstant. We cover $E$ by varieties on
which the Hilbert function bound and the cell bound of Walsh
give comparable quantities. The reason for considering several
degrees is that a component of the common zero set can disappear
when we increase the degree. At a fixed point its local dimension
can drop only $b$ times.

Fix an integer $H>2b+2$
depending only on $b$. For $0\le j\le b+1$ let $V_j$ be the complex common zero set of
all polynomials of degree at most $H^j D$ vanishing on $E$. At each $p\in E$ the local
dimensions are nonincreasing integers between $0$ and $b$, so at two consecutive indices
they agree. Choose an irreducible component of $V_{j+1}$ through $p$ of this common
dimension. It lies in a component of $V_j$ through $p$, necessarily of the same
dimension, and hence equals it. Group the chosen components according to $j$ and their
dimension $a$, and let $V$ be the union of the distinct components in one group. By the
Hilbert function lower bound of Chardin and Philippon in the form of \cite[Theorem
2.6]{Walsh},
\[
 \deg(V)D^a\lesssim_b h_V(H^{j+1}D)\le h_E(H^{j+1}D).
\]
The last inequality holds because every polynomial of the indicated degree zero on $E$
is zero on $V\subset V_{j+1}$. For the first inequality, in the notation of
\cite[Definition 2.4]{Walsh}, $\delta(V)\le H^jD$ since each component of $V$ is a
component of $V_j$. Indeed take a basis of the space of polynomials
of degree at most $H^jD$ vanishing on $E$. Their common zero set
is $V_j$, which may have other components besides those in $V$. The degree
$H^{j+1}D$ is therefore at least $2(b-a)\delta(V)$. For $a=b$ use the monomial count. By
\eqref{dilate} in dimension $b$ the upper bound is $O_b(h_E(D))$. By the cell bound
\cite[Theorem 1.5]{Walsh}, the real points of each irreducible component $V'$ of $V$
meet $O_{b,C}(\deg(V')D^a)$ components of $\R^b\sm Z(f)$. Sum over $V'$ using
$\sum_{V'}\deg(V')=\deg(V)$, and then over the bounded number of groups.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{partitionmain}]
Process the points in stages, always using this same $\lambda$. At a stage write $E$ for
the remaining points and $v=w(E)$. If $v<\lambda$ keep the remaining points together,
set aside no incidences there and stop.

Otherwise apply Lemma~\ref{layers} to $E$, followed by Proposition~\ref{ranktheorem}.
For each nonempty $E_i$ use Lemma~\ref{partition} with $T=T_i$ and
\[
 K_i=\xi w(E_i)/\lambda
\]
for a sufficiently small $\xi>0$ depending only on $N$. We have $K_i\le T_i^N$ by
\eqref{spread} and the monomial count. Writing $Z_i$ for the zero set of the resulting
polynomial, we have by \eqref{spread} and \eqref{pcap}
\[
  w(E_i\cap Z_i)\le\lambda h_{E_i\cap Z_i}(T_i)
       \le C_N\lambda K_i=C_N\xi w(E_i)\le \tfrac12 w(E_i).
\]
Pass these points to the next stage with all their original incidences. For each open
cell keep its points of $E_i$ as one subset, of weight $O_{N,h}(\lambda)$ by \eqref{pcap}.
Make the deletions of Proposition~\ref{ranktheorem} permanent only at these points. All
the deletions at a given point therefore take place in a single application of
Proposition~\ref{ranktheorem}. In particular the entire set of incidences set aside at
that point satisfies \eqref{intersection}.

Count a visit by $X$ to a subset only if it contains a remaining selected point of $X$.
Apply Lemma~\ref{vis} to $E_{Xi}$ for each $i$, in $\R^N$. By
Proposition~\ref{ranktheorem} and \eqref{total}, the number of visits at this stage is at most
\[
 C_N\sum_i h_{E_{Xi}}(T_i)\lesssim_{N,h} \deg(X)(v/\lambda)^{1-1/h}.
\]
The weight $v$ falls by at least a factor of two at each stage. Summing this geometric
series and including a possible final visit gives
$O_{N,h}(\deg(X)(1+(w(P)/\lambda)^{1-1/h}))$.
\end{proof}

\section{Incidence estimates allowing tangencies}\label{tangencies}
What can replace transversality when all the varieties through a
point are tangent to the same line? Even for curves a first
derivative cannot distinguish $y=ax^2$ for different $a$ at the
origin. Their second derivatives do distinguish them.

From now through Section~\ref{other} the points may be complex.
All tangent spaces and dimensions in these sections are complex. We say that two members $X,Y\in\XX_p$,
smooth at $p$, have \emph{second-order contact} at $p$
if there are vectors $v\ne0$ and $a$ such that
\begin{equation}\label{arc}
                           p+tv+t^2 a
\end{equation}
lies on both varieties modulo $t^3$. In other words, for local
defining equations $f$ of both varieties with independent differentials
for each variety separately, we require
\begin{equation}\label{second}
         Df(p)v=0,\qquad Df(p)a=-\tfrac12D^2f(p)[v,v].
\end{equation}
The first condition says $v\in T_pX\cap T_pY$. If this intersection
is a line, we need only choose one nonzero $v$ on it and solve a
linear system for $a$. Equivalently, two parametrized curves, one
on each variety, can have the same nonzero velocity and the same
acceleration at $p$. This follows by writing each variety locally
as a graph. In particular the definition is independent of the
choice of equations.

\goodbreak
\begin{theorem}\label{one}
Let $\XX$ consist of $k$-dimensional varieties of degree at most $D$
in $\C^d$, smooth at their selected points. Assume \eqref{twopoints}
and suppose that for each $p$ and distinct $X,Y\in\XX_p$,
\begin{equation}\label{adj}
            \dim(T_pX\cap T_pY)\in\{0,k-1,k\}.
\end{equation}
If no such pair has second-order contact at $p$, then
\begin{equation}\label{easy}
                   I\le m+n+C_{k,D} b^{1/3}(mn)^{2/3}.
\end{equation}
\end{theorem}

For curves and surfaces \eqref{adj} is automatic. For example, in
$\C^4$ consider
\[
              X_j=\{(x,y,z,w):z=jy,\ w=jx^2\},\qquad j\in\C.
\]
Two distinct members meet only at zero. Their tangent planes
meet in the $x$-axis. For velocity $(1,0,0,0)$ the coefficient of
$t^2$ in $w$ would have to equal both indices. Thus we may use
Theorem~\ref{one} even if all $n$ surfaces are present at the
origin. One can also take $(z,w)=j(x^2,y^2)$, where all the tangent
planes coincide. Here the two quadratic equations would force both
components of the velocity in the domain to vanish.

One sufficient condition for the absence of second-order contact
is that the local algebra of the intersection at $p$ have complex
dimension at most two. In fact \eqref{arc} would give a surjection
onto $\C[t]/(t^3)$, since a linear coordinate has nonzero linear
coefficient along the arc. Proposition~\ref{minors} gives a weaker
test than the one in Theorem~\ref{one}, involving only the rank of a matrix.

The reason for looking at the second derivative is particularly
simple for plane curves. If $y=f(x)$, replace the point $(x,f(x))$
by $(x,f(x),f'(x))$. Curves with a common tangent at the point
still meet after this change, but the new tangent has direction
$(1,f'(x),f''(x))$. Thus two distinct second derivatives now give
transverse curves. For surfaces the first issue is what to record
when the two tangent planes have only a line in common. We treat
this in Section~\ref{lifts}.

Ellenberg, Solymosi and Zahl \cite{ESZ} used the slope
construction to count tangencies of plane curves.
Zahl \cite[Definition 7 and Lemma 8]{ZahlHigher} used successive
derivatives for higher-order tangencies. We will keep track of
how many different choices of the extra coordinates are needed
at a given point.

For surfaces there is a different way of allowing tangencies. It
will be useful in the application to polynomial images.

\begin{cor}\label{surfeasy}
Let $\XX$ consist of surfaces of degree at most $D$ in $\C^d$,
smooth at their selected points. Assume \eqref{twopoints}. Suppose each pair
of members of $\XX_p$ has isolated intersection at $p$ and no
three-space contains more than $K$ of the tangent planes at $p$,
counted with multiplicity, for any $p\in P$. Then
\begin{equation}\label{three}
                  I\lesssim_{D,K} m+n+b^{1/3}(mn)^{2/3}.
\end{equation}
\end{cor}

Here and below a restriction on spaces of dimension three is
understood to include subspaces of smaller dimension. We give the
more precise statement in Theorem~\ref{surfaces}. For example take
\[
      X_j=\{(x,y(1,j,j^2),jx^l):x,y\in\C\}\subset\C^5,\qquad l\ge3 .
\]
Two members meet only at zero and agree along the $x$-axis through
order $l-1$. But any three of their tangent planes span a four-space,
by the Vandermonde determinant. Thus $K=2$ works for every $l$.
The constant in \eqref{three} can depend on $l$.

For curves one can dispense with a test on the derivatives altogether.
In Corollary~\ref{curves} we prove that for $n$ distinct irreducible
curves of degree at most $D$ in $\C^d$,
\begin{equation}\label{curveintro}
 I\le m+(s-1)n+C_{D,s}
              b^{1/(2s-1)}m^{s/(2s-1)}n^{(2s-2)/(2s-1)}
\end{equation}
if any $s$ distinct points are selected together on at most $b$ curves.
Singular points are allowed in this statement. In the complex plane,
Sheffer, Szab\'o and Zahl \cite{SSZ} obtained these powers with an
additional $m^\varepsilon$ in the mixed term. See also
\cite{WYZ,Le,Mak} for other assumptions on algebraic families.

For example, given $P\subset\C^2$ of size $m$ and $c\in\C$ nonzero,
\[
 |\{(x,y)\in P^2:(x_1-y_1)^2+(x_2-y_2)^2=c\}|\lesssim m^{4/3}.
\]
Use one conic with center $y$ for each $y\in P$. The conics are
irreducible since $c\ne0$, and two different points determine at
most two centers, by subtracting the two equations and intersecting
the resulting line with a conic. Apply \eqref{curveintro} with $s=b=2$.
In particular tangencies between the conics need no separate
treatment. After dilation this is a special case of Zahl's
estimate for complex unit circles \cite[Corollary 1.4]{Zahl}.
See also \cite[Corollaries 2.7 and 2.8]{ST} and the two-parameter
result of Le \cite{Le}.

\section{Local estimates and repeated partitions}\label{local}

Consider two surfaces through $p$ with distinct tangent planes.
After one application of Theorem~\ref{partitionmain} with $h=2$,
both incidences can be left to count only if the two planes
meet in a line. To apply the theorem again we will add that line
to the coordinates of $p$. For many surfaces at the same point
we have to decide how many different lines to record. This is
why the next estimates involve local quantities.

We work over $\C$. Throughout
Sections~\ref{local}--\ref{other}, unless otherwise specified, the
members of $\XX$ have dimension $k\ge1$ and degree at most $D$.
Each member is smooth at its selected points. We start with the
assumption that any $s$ distinct points are selected together on at
most $b$ varieties, where $s\ge2$ is an integer. Put
\[
               \cost(x,n)=\big(bx^s n^{2s-2}\big)^{1/(2s-1)} .
\]
All the incidence estimates in these sections also hold under
\eqref{excess} for real $s>1$, replacing $(s-1)n$ by $un$ and
allowing the constant to depend on $u$. We will prove them in this
form. When a theorem explicitly assumes the two-point condition
we take $s=2$ and $u=1$.

At a common marked point $p$ call a pair \emph{separated} if either of the following holds.
\begin{enumerate}
\item The tangent spaces have zero intersection.
\item The tangent spaces coincide or intersect in a hyperplane of each, and the two
objects have no second-order contact at $p$.
\end{enumerate}
For curves and surfaces this simply means that the pair has no
second-order contact. Proposition~\ref{minors} gives a weaker
hypothesis involving only the rank of a matrix.

\begin{theorem}[One pair in each subfamily]\label{pairtest}
Suppose that any two distinct points are selected together on at most $b$ objects.
Suppose that among every $r+1$ objects selected at any one point there are two separated
there. Here $r\ge1$ is an integer. Then
\[
 I\le rm+n+C_{k,D}\, r^{4/3} b^{1/3}(mn)^{2/3}.
\]
If \eqref{adj} holds, in particular for curves and surfaces, the power $r^{4/3}$ can be
replaced by $r^{2/3}$.
\end{theorem}

For $r=1$ this gives Theorem~\ref{one}. We keep track of the
two possible obstructions to separation at each point.

\termhead{A local version.}
At each $p$ write $d_p$ for the largest size of a subfamily of $\XX_p$ containing no
separated pair. Write $\rho_p$ for the largest size of a subfamily in which every two
labels satisfy
\[
 1\le\dim(T_pX\cap T_pY)\le k-2.
\]
Both maxima are zero at unused points and at least one otherwise. We have $\rho_p\le
d_p$. Under \eqref{adj}, $\rho_p=1$ at every used point.

\begin{theorem}[Local form]\label{localform}
Put $M=\sum_p \rho_p d_p$. Then
\begin{equation}\label{localbound}
 I\le \sum_p d_p+(s-1)n+C_{k,D,s}\cost(M,n).
\end{equation}
\end{theorem}

Theorem~\ref{pairtest} follows by setting $s=2$ and using $M\le r^2m$, or $M\le rm$
under \eqref{adj}. The proof first treats the case \eqref{adj} and then shows how to group the
other tangent spaces. This grouping is where the factor $\rho_p$ arises.

Write $a_p$ for the largest size of a subfamily of $\XX_p$ whose members are
\emph{pairwise} in second-order contact at $p$. The arc may differ from pair to pair.
Under \eqref{adj} we have $a_p=d_p$, giving the following special case.

\begin{cor}[Second-order contact]\label{contact}
Under \eqref{adj} let $M=\sum_p a_p$. Then
\begin{equation}\label{maincount}
 I\le M+(s-1)n+C_{k,D,s}\cost(M,n).
\end{equation}
\end{cor}

\begin{samepage}
For surfaces we can sometimes replace pairwise second-order
contact by the existence of an actual common curve.
\begin{theorem}[Surfaces]\label{surfaces}
Let $k=2$. For every $p$ define
\begin{enumerate}
\item $c_p$ to be the largest number of members of $\XX_p$ containing a common algebraic
curve through $p$,
\item $q_p$ to be the largest number of members of $\XX_p$ pairwise in second-order
contact at $p$ whose tangent planes are all contained in a single subspace of dimension
at most three.
\end{enumerate}
Then \eqref{maincount} holds with
\begin{equation}\label{surfaceM}
 M=\sum_{p\in P}\max(c_p,q_p).
\end{equation}
\end{theorem}
\end{samepage}

\begin{proof}[Deduction of Theorem~\ref{one} and Corollary~\ref{surfeasy}]
For Theorem~\ref{one} we have $a_p\le1$, so take $s=2$ in
Corollary~\ref{contact}. For Corollary~\ref{surfeasy} the isolated
intersection assumption gives $c_p\le1$ and the assumption on
three-spaces gives $q_p\le K$. Take $s=2$ in Theorem~\ref{surfaces}
and use $M\le Km$ for $K\ge1$.
\end{proof}

\subsection*{Adding coordinates to the points}
We make two preliminary observations so we can work directly
with the equations for the added coordinates.

First use the projection of Section~\ref{partitionstatement},
now taking the target dimension to be at least
\[
            \max\big\{3k,\,2k+2\textstyle\binom{k+1}{2}\big\}
\]
if a reduction is needed. Require injectivity also on each sum
of three tangent spaces and on the span of the first and second
derivatives of local parametrizations of each pair at a mark.
These are finitely many conditions on spaces of at most the
displayed dimension. Thus the projection preserves second-order
contact in both directions. It preserves common curves as well,
since it is finite and injective on the union. In fact, the
inverse image of a common curve on any one member lies on all
the others by injectivity.

For a bounded-degree variety in this fixed ambient space one can use polynomial systems
of bounded length and degree with full Jacobian rank equal to the codimension at the
selected points. Here is one justification. Put $k=\dim X$ for this argument. For a
smooth $p\in X$ and $v\notin T_pX$, project $X$ finitely to a hypersurface in
$\C^{k+1}$, separating $p$ from all other points in its inverse image and preserving
independence on $T_pX+\C v$. A generic map works since the projective directions from
$p$ to $X$ have closure of dimension at most $k$. The image is smooth at the projected
point as in Section~\ref{partitionstatement}. Its defining equation pulls back to a
polynomial of
degree at most $D$ vanishing on $X$ with differential nonzero on $v$. The same
projection argument separates any exterior point from $X$, using the directions from
that exterior point. Hence a basis of all the degree at most $D$ equations vanishing on
$X$ cuts it out and has Jacobian kernel $T_pX$ at every selected point. The whole
ambient space has an empty system. Choosing a maximal independent subset of the Jacobian
rows gives local equations at each selected point. The implicit function theorem and
equality of dimensions justify this last assertion.

Our second observation lets us apply the partition to a list
of polynomial equations without first finding the irreducible
components of its zero set or checking smoothness.

\begin{cor}\label{complexpart}
For points in $\C^N$ the conclusion of Theorem~\ref{partitionmain}
holds for systems of polynomial equations of bounded degree and
length. In \eqref{intersection} use the kernel of the Jacobian of
each given system. The number of visits per system is
$O(1+(w(P)/\lambda)^\theta)$, with constants depending on $N,h$
and the degree and length bounds.
\end{cor}
\begin{proof}
At each mark choose equations whose Jacobian rows form a basis
for the row space of the full Jacobian. There are boundedly many
choices for each system. At this mark the chosen subsystem defines
a smooth variety locally, with tangent space equal to the original
kernel. For the empty subsystem use the whole space.

Assign the mark to the unique irreducible component of this
subsystem through it. The sum of the component degrees is bounded
by B\'ezout. Apply the complex version of Theorem~\ref{partitionmain}
to all these components at once and add their visit bounds for
each original system. The new equations are used only for this
partition. We retain all the original equations at the next step.
\end{proof}

\termhead{Counting after several partitions.}
We call $(p,z)$ a copy of $p$ when $z$ records some additional
data. We retain $p$ among the coordinates, so copies of distinct
points are distinct. A partition below always treats the copies
at all the points together. For instance, if at each $p$ we
choose one tangent line, there are at most $m$ positions in all,
regardless of how many different lines occur.

\begin{lemma}\label{charging}
Let $B\ge0$. Suppose that for each $L\ge1$ we use a bounded
number of applications of Corollary~\ref{complexpart} with $h=2$,
unit weights and $\lambda=2L$. In each application suppose
there are $O(M)$ positions, each original variety gives boundedly
many systems of bounded complexity, and each original mark is used
at most once. Assume $M$ is at least the number of original points
used. Let $R$ be the total number of marks kept by the partitions.
If $I\le B+O(R)$ with all bounds uniform in $L$, then under
\eqref{excess}
\[
                      I\le B+un+C\cost(M,n).
\]
The constant depends only on $s,u$ and the indicated bounds.
\end{lemma}
\begin{proof}
Repeat the count in \eqref{generaltrade} with unit weights and
$\lambda=2L$. In each set of the partition let $A$ be the
set of original points represented. Each visiting variety contributes
at most $|P_X\cap A|$ since its marks are used only once. Also
$\sum |A|\lesssim M$. Thus for $1\le L\le M$
\[
                    R\lesssim un\sqrt{M/L}+bML^{s-1}.
\]
Here we split the sets into subsets of size at most $\lfloor L\rfloor$
as before. The same bound holds for $0<L<1$ by using singletons.
Take $L=(n^2/(b^2M))^{1/(2s-1)}$ for $M,n>0$. If $L\le M$ this
gives $R\lesssim\cost(M,n)$. Otherwise apply \eqref{excess} directly
to the original points to get $I\le un+bM^s\le un+\cost(M,n)$.
In particular the coefficient of $un$ is one, independently of
the number of applications.
\end{proof}

\section{Recording a tangent subspace}\label{lifts}
We explain the two constructions first for surfaces. Suppose all
the remaining tangent planes at $p$ contain the same line $U$.
Record $(p,U)$ instead of $p$. For each surface use the set of
pairs $(x,U')$ where $x$ is on the surface and $U'$ is a line
in its tangent plane at $x$. If two different tangent planes
contain $U$, a motion of $U$ with $p$ fixed cannot be tangent
to both of these new sets. Thus a nonzero common tangent at $(p,U)$
has to move $p$, and the motion of $U$ prescribes an acceleration
at $p$. The construction with a three-space containing both
planes gives the same conclusion. We make this precise in any
dimension.

Write $V$ for the reduced ambient vector space. For a fixed subspace dimension let $U$
range over the corresponding Grassmannian, the space of linear subspaces of $V$ of that
dimension. Associate to each variety $X$ two incidence conditions at its smooth points.
\begin{align}
 x\in X,\qquad U&\subset T_xX,\label{sub}\\
 x\in X,\qquad T_xX&\subset U.\label{sup}
\end{align}
They have bounded algebraic complexity in affine coordinates. In fact, write $U$ as the
graph of a linear map in a coordinate chart. A generic choice of coordinates suffices
for the finite list of subspaces under consideration in one application. For \eqref{sub}
impose the equations of $X$ and require their differentials to vanish on a graph basis.
For \eqref{sup} use the local equations of Section~\ref{local}. By
a nonzero minor of the Jacobian, a basis of its kernel is a rational function of $x$
near the mark. Require that this basis lie in the indicated graph and clear the
denominators. The finitely many possible choices of equations and minors give boundedly
many systems per object. We mark each incidence in only one system. The ranks and
degrees are bounded in terms of $k,D$. The extra zeros created by clearing denominators
are not marked. Near a mark these conditions describe smooth bundles of subspaces.
To check that the written equations give the right Jacobian
kernels, fix $x$ and write $T=T_xX$. A variation of $U$ is a map
$A:U\to V/U$. In \eqref{sub} the linearized equations require
$\operatorname{im} A\subset T/U$. In \eqref{sup} they require
$A|_T=0$. These are exactly the tangent spaces to the corresponding
families of subspaces with $x$ fixed. Every tangent vector to $X$
also lifts, by using a local frame for $T_xX$. This identifies the
full kernels, since clearing a nonvanishing denominator does not
change the kernel at a zero.

\begin{lemma}\label{two}
Let $T=T_pX$, $T'=T_pY$ and $K=T\cap T'$. In \eqref{sub} take $U=K$,
or in \eqref{sup} take $U=T+T'$. If the two resulting varieties have
a common nonzero tangent vector at $(p,U)$, then $X$ and $Y$ have
second-order contact at $p$.
\end{lemma}
\begin{proof}
Write a common tangent vector as $(v,A)$, with $v\in K$ and
$A:U\to V/U$. In graph coordinates $A$ describes the first-order
change in $U$. If $v=0$, then in \eqref{sub} its image is contained
in $(T\cap T')/U=0$. In \eqref{sup} it vanishes on $T+T'=U$.
In either case $A=0$. Thus a nonzero common tangent has $v\ne0$.

Fix $u\in K$. As $p$ moves on $X$ with velocity $v$, the possible
derivatives $w$ of a tangent vector initially equal to $u$ form
a coset of $T$. Indeed, differentiating $Df(x)u(x)=0$ gives
\[
                    Df(p)w=-D^2 f(p)[v,u]
\]
for regular local equations $f$ of $X$. A local tangent frame
gives one solution and adding an arbitrary vector of $T$ gives
all the others. The same description holds on $Y$.

In \eqref{sub} any representative of $A(u)$ works on both varieties,
since the moving subspace lies in each moving tangent space.
In \eqref{sup} the two cosets have the same image $A(u)$ modulo
$U=T+T'$, so they intersect. Thus, writing $F$ for the combined
list of local equations, we have proved
\begin{equation}\label{mixedtest}
 D^2F(p)[v,u]\in\operatorname{im}DF(p)\qquad\text{for all }u\in K.
\end{equation}
Take $u=v$. A common solution $w$ gives the arc
$p+tv+t^2w/2$ by \eqref{second}.
\end{proof}

It is important to record the whole intersection or the whole
sum. This is what excluded a motion of $U$ with $p$ fixed.
If $T=T'$ either choice records the tangent space itself.

\begin{prop}[A test using the equations]\label{minors}
With $F$ as above, put $r=\rk DF(p)$ in ambient dimension $N$.
Adjoin to $F$ all minors of size $r+1$ of $DF(x)$. In
Theorem~\ref{one} it suffices that the enlarged system have
Jacobian rank $N$ at $p$ for each pair. The dimension hypothesis
\eqref{adj} is unchanged.

The same test can replace the absence of second-order contact
in the definition of separation. In Corollary~\ref{contact} and
Theorem~\ref{surfaces} one may use pairwise failure of this test
in the definitions of $a_p$ and $q_p$, leaving $c_p$ unchanged.
\end{prop}
\begin{proof}
Failure of the test is equivalent to \eqref{mixedtest} for some
nonzero $v\in K$. To see this, use constant invertible row and
column operations to put $DF(p)$ in block form with an identity
block of size $r$ and all other entries zero. These operations
preserve the span of the minors. The derivatives of the minors
in direction $v$ vanish exactly when the complementary block of
$D(DF)(p)[v]$ is zero, which is \eqref{mixedtest}. If $r=N$ there
is nothing to check.

The two cosets in the proof of Lemma~\ref{two} give an intrinsic
description of \eqref{mixedtest}. Their representatives can be chosen
in the spans of the first and second derivatives of local
parametrizations. Thus the projection in Section~\ref{local}
preserves this condition. A common nonzero tangent in either
construction of Lemma~\ref{two} therefore forces failure of the
test. This proves the stated replacements in the arguments below.
When $\dim K=1$ it suffices to take $u=v$, and the two tests agree.
\end{proof}

For example the surfaces $z=j(x^2+y^2)$, for distinct $j$, have the same tangent plane
at the origin and common complex lines there. Their quadratic differences have
nonsingular Hessians, so they pass the rank test at that point. This illustrates why a
condition on derivatives can apply even when the local intersection is not isolated. The
counting hypothesis is still needed.

\begin{lemma}\label{pencil}
Suppose that a family of $k$-spaces has the property that any two different spaces meet
in dimension $k-1$. Either all contain a single $(k-1)$-space, or all are contained in a
single $(k+1)$-space, provided there are at least two distinct spaces.
\end{lemma}
\begin{proof}
Choose two different members $T,T'$ and put $K=T\cap T'$, $W=T+T'$. A member failing to
contain $K$ is spanned by its two different hyperplanes of intersection with $T$ and
$T'$, so is contained in $W$. If there is such a member $B$, a member $A$ containing $K$
but outside $W$ would have $A\cap W=K$ and hence $\dim(A\cap B)\le k-2$. This is impossible.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{contact}]
Fix a scale $L$ as in Lemma~\ref{charging}. Apply the partition with $h=2$ to the
original marks. At this and every subsequent step we count and
remove each mark kept by the partition. All tangent spaces of the
remaining labels at a point meet pairwise nontrivially. By \eqref{adj} two different spaces
in this family meet in dimension $k-1$.

At locations with at least two different spaces choose one alternative of
Lemma~\ref{pencil}. Record the common $(k-1)$-space in \eqref{sub}, or the common
$(k+1)$-space in \eqref{sup}. Apply one partition of each type for all the chosen locations
together, with $h=2$ as before. For any two remaining labels
with different original tangents, the recorded space was exactly their intersection or
exactly their sum. The lifted tangents have a common nonzero vector by
\eqref{intersection}. By Lemma~\ref{two} these original labels have second-order contact.
If there was only one tangent space at a location we skip this step there.

At $p$ there are now at most $a_p$ distinct tangent spaces represented, by taking one
label of each type. Replace $p$ by one copy $(p,T)$ for each represented space $T$ and
mark each remaining label only at the copy with its own tangent. Apply one partition to
all these copies using \eqref{sub} in dimension $\dim U=k$. For two labels left at a given
copy we again have second-order contact by Lemma~\ref{two}. For labels at different
copies of the same original point the previous step already proved this. Thus at most
$a_p$ labels in total remain at $p$.

There are at most $M$ copies in any of these applications. Discard unused original
points at the start. Each object is marked at only one copy of each point within an
application, and every mark counted is removed before the next application.
Lemma~\ref{charging} with $B=M$ proves the result.
\end{proof}

\subsection*{Proof of the local form in arbitrary dimension}
We need a simple fact about $k$-spaces meeting a fixed $k$-space $A$ in a hyperplane. To
each such $T$ attach the pair of subspaces
\[
 H_T=T\cap A,\qquad W_T=T+A.
\]
Their dimensions are $k-1$ and $k+1$. If $H_T\ne H_{T'}$ and $W_T\ne W_{T'}$, then
\begin{equation}\label{neigh}
 \dim(T\cap T')=k-2.
\end{equation}
Indeed $W_T\cap W_{T'}=A$ and the two hyperplanes in $A$ intersect in dimension $k-2$.
When such a pair occurs we necessarily have $k\ge2$. Two distinct spaces with the same
$H$ have intersection exactly $H$, and two distinct spaces with the same $W$ have sum
exactly $W$.

\begin{proof}[Proof of Theorem~\ref{localform}]
Put $M=\sum_p\rho_pd_p$. We will first leave $O(\rho_pd_p)$
marks at $p$. A final application to disjoint pairs will give the
coefficient one on $\sum_p d_p$.

Fix $L\ge1$ and use Lemma~\ref{charging} throughout with this
choice of $L$. As before, we count and remove the marks kept by
each partition. After the first partition at the original points,
any two tangent spaces still represented at $p$ meet nontrivially.

Choose a maximal list of these spaces with pairwise intersection
dimensions at most $k-2$. Taking one label for each space shows
that the list has length at most $\rho_p$. Every remaining tangent
space either belongs to the list or meets some member of it in a
hyperplane, since otherwise we could enlarge the list. Assign each
label to one such member, assigning a label whose space is on the
list to that space itself.

Fix one of the resulting groups and write $A$ for the space to
which it was assigned. We can afford $d_p$ copies of $p$ for
this group in each partition. We shall count the marks in three
subsets of the group, leaving at most $d_p$ marks in each.
First consider those with tangent space $A$. Apply the partition
with \eqref{sub} at $(p,A)$. The recorded space is the full
intersection for every pair in this subset. By Lemma~\ref{two},
any two labels still present have second-order contact. Thus at
most $d_p$ remain.

For the other labels index the tangent space $T$ by the row
$H_T$ and the column $W_T$ defined above. Several distinct
tangent spaces may have the same two indices. If two labels differ
in both indices, their tangent spaces meet in dimension $k-2$ by
\eqref{neigh}. This dimension must be positive by the first
partition, so the labels cannot form a separated pair. We need
only consider pairs in a common row or a common column.

\termhead{How many rows and columns are needed?}
Choose a maximal list of occupied entries in pairwise distinct
rows and pairwise distinct columns. By taking one label from
each entry and using \eqref{neigh}, we see that the list has
length at most $\rho_p$. Every occupied entry belongs to a
listed row or a listed column, since otherwise we could add it
to the list. Assign all labels in each entry to its row if
the row is listed, and to its column otherwise. This gives the
two remaining subsets of the group.

Consider the labels assigned to rows. There are at most
$\rho_p\le d_p$ rows to record, but we have no bound yet on the
number of columns. Apply one partition using \eqref{sub} at
$(p,H_T)$ for each of these rows. We claim that at most $d_p$
columns are still represented. Indeed, choose one surviving
label from each such column. Two chosen labels in different
rows differ in both indices, so cannot be separated. Two in
the same row have different tangents whose full intersection
is that row. Their marks were set aside at the same copy in
the partition just made. Thus \eqref{intersection} and
Lemma~\ref{two} give second-order contact. The chosen labels
contain no separated pair, proving the claim.

We can now afford one copy $(p,W_T)$ per surviving column.
Use \eqref{sup} at these copies. Two different tangent spaces
in a common column span that column, so Lemma~\ref{two} gives
second-order contact for surviving labels of this kind as well.
We have dealt with every pair of distinct tangent spaces,
including different spaces in the same entry. Selecting one
label per tangent space now shows that at most $d_p$ spaces
remain. Record $(p,T)$ in \eqref{sub} once for each of them.
This treats pairs with equal tangents and leaves at most $d_p$
labels in total from the subset assigned to rows.

For the labels assigned to columns first record the at most
$\rho_p$ listed columns using \eqref{sup}. One label from each
surviving row gives a family without a separated pair by the
same argument. Thus we can record the at most $d_p$ surviving
rows using \eqref{sub}, then the individual tangent spaces as
above. This leaves at most $d_p$ further labels.

Each partition described for one group is applied simultaneously
to all groups at all points. We may identify coincident copies,
since we only use \eqref{intersection} for pairs that were already
at the same copy. Each label at $p$ was assigned to one group
and one subset of that group, so its mark occurs at most once
per application. We use at most $\rho_p d_p$ copies over $p$
per application, hence at most $M$ positions in all. The three
subsets of each group together leave at most $3d_p$ marks,
giving the promised bound of $3\rho_p d_p$ at $p$.

\termhead{The linear term.}
If $l_p$ marks remain, take a maximal collection of disjoint
separated pairs among them. At most $d_p$ marks are unmatched.
For each pair record its full tangent intersection in \eqref{sub}.
The only possible dimensions are $k-1$ and $k$, since the first
partition rules out transversality. Use one partition for each
dimension. At least one mark from every pair is kept by
Lemma~\ref{two}, even if some copies coincide. The pairs are
disjoint, so each original mark occurs at most once, and the
number of positions is at most $3M/2$.

If these last partitions keep $R_p$ marks over $p$, then
$l_p\le d_p+2R_p$. Hence $I\le\sum_p d_p+2R$, where $R$ counts
the marks kept in all the partitions. Lemma~\ref{charging} gives
\eqref{localbound}.
\end{proof}

\section{Following a common arc}\label{higher}
The curves $y=0$ and $y=x^l$ at the origin explain why a single
derivative need not suffice. Recording the first $l-1$ derivatives
as extra coordinates gives two curves which still meet, but now
have distinct tangents. The same idea works in any ambient dimension
if we choose a common parameter on the curves. For surfaces an
extra difficulty arises. At a given order each surface permits an
affine line of possible next coefficients, and we need one
coefficient which works for all the surfaces at once.

Fix a linear functional $\lambda$ on $V$. A normalized arc of order $j\ge1$ is a
polynomial expression
\begin{equation}\label{arcj}
 x(t)=p+x_1t+\cdots+x_jt^j,\qquad
 \lambda x_1=1,\qquad \lambda x_i=0\quad(2\le i\le j).
\end{equation}
It belongs to the order $j$ equations of $X$ if $f(x(t))=0\bmod t^{j+1}$ for every
chosen equation $f$ of $X$. These are polynomial equations in the displayed coordinates,
and the order zero equations retain the original position. At the entry to this
construction choose one functional nonzero on each of the finitely many common lines to
be used. Such a choice is possible because the field is infinite.

\begin{lemma}[The next coefficient]\label{next}
Let a normalized arc \eqref{arcj} solve the order $j$ equations of $X$. The set of possible
$x_{j+1}$ extending it by one order, with $\lambda x_{j+1}=0$, is an affine space of
direction $T_pX\cap\ker\lambda$. Suppose the same arc solves the equations of $Y$ and
$T_pX\cap T_pY=\C x_1$. If the Jacobian kernels of their order $j$ equations including
the normalizations have a common nonzero vector, then their two sets of possible next
coefficients intersect.
\end{lemma}
\begin{proof}
If $[t^i]$ denotes the coefficient of $t^i$, the equations for a
new coefficient $z$ are
\[
       Df(p)z=-[t^{j+1}]f(x(t)),\qquad \lambda z=0.
\]
Existence follows by using independent local defining equations at the smooth point.
Their differentials, together with $\lambda$, are independent since $\lambda x_1=1$. The
other equations follow by local analytic identities, or by parametrizing the smooth germ
with $\lambda(x-p)$ as one coordinate.

For the second assertion, a vector in the common Jacobian kernel
varies the coefficients $p,x_1,\ldots,x_j$ of the given arc.
Write these variations as $b_0,b_1,\ldots,b_j$ and put
$b(t)=\sum_{i=0}^j b_it^i$. Substituting $x(t)+\epsilon b(t)$
in the equations of the arc and taking the coefficient of
$\epsilon$ gives
\[
 Df(x(t))b(t)=0\bmod t^{j+1},\qquad
 \lambda b_i=0\quad(1\le i\le j)
\]
for both systems. There is no normalization on $b_0$ since $p$
is allowed to move.

Suppose $b(t)$ is nonzero. Its first nonzero coefficient $b_l$
belongs to both tangent spaces, by taking the coefficient of
$t^l$ in the displayed equations. If $l\ge1$ this would place
$b_l$ in $\C x_1\cap\ker\lambda=\{0\}$. Thus $b_0$ is nonzero
and we can scale the vector to have $b_0=x_1$.

We now compare $b(t)$ with the derivative of the given arc.
Differentiation gives $Df(x(t))x'(t)=0\bmod t^j$ for both
systems. The difference $b(t)-x'(t)$ has zero constant term
and all its coefficients belong to $\ker\lambda$. If its
first nonzero term had degree less than $j$, the argument
above would again put its coefficient in $\C x_1\cap\ker\lambda$.
Thus $b(t)=x'(t)+b_jt^j$. Put
\[
 \widetilde x(t)=x(t)+\frac{b_j}{j+1}\,t^{j+1}.
\]
This arc is normalized and has derivative $b(t)$. Since
$\widetilde x(t)$ agrees with $x(t)$ modulo $t^{j+1}$, we have
\[
 \frac{d}{dt}f(\widetilde x(t))
 =Df(\widetilde x(t))b(t)
 =Df(x(t))b(t)=0\bmod t^{j+1}.
\]
The constant term of $f(\widetilde x(t))$ is $f(p)=0$.
In characteristic zero it follows that $f(\widetilde x(t))$
vanishes modulo $t^{j+2}$ for both systems, as required.

\end{proof}

\begin{lemma}[Finite termination]\label{termination}
There is an integer $J$ depending only on the initial dimension and degree bounds after
projection such that if a family through $p$ has a common normalized arc of order $J$,
its common zero set contains a curve through $p$.
\end{lemma}
\begin{proof}
Translate $p$ to the origin and write $N$ for the ambient
dimension. The equations of all the members together have
degree at most $D$. Replacing the list by a basis of its
linear span changes neither the common zero set nor the
equations on an arc. Padding this basis with zeros, we obtain
a list $F$ of exactly $\binom{N+D}{N}$ polynomials with zero
constant term. In particular, the coefficient space of such
lists depends only on $N,D$.

Write $\mathfrak m=(x_1,\ldots,x_N)$ and, for $i\ge1$, put
\[
 h_i(F)=\dim_\C \C[x_1,\ldots,x_N]/\big((F)+\mathfrak m^i\big).
\]
A normalized arc of order $j$ gives $h_{j+1}(F)\ge j+1$.
Indeed, substitution along the arc maps this quotient onto
$\C[t]/(t^{j+1})$. The equations vanish to the required order,
each coordinate has zero constant term, and the linear
form $\lambda$ maps to $t$.

For fixed $i$ the condition $h_i(F)\ge i$ defines a Zariski
closed subset of the coefficient space. To see this, work in
the monomial basis of degrees less than $i$. The image of
$(F)$ is spanned by the products of the listed equations
with these monomials, truncated at degree $i-1$. The condition
is an upper bound on the rank of the matrix of their
coefficients, hence is given by the vanishing of minors.

These closed subsets decrease with $i$. Indeed $h_1(F)=1$,
and the dimensions increase strictly until two consecutive
ones agree. Equality $h_i(F)=h_{i+1}(F)$ means
$\mathfrak m^i\subset (F)+\mathfrak m^{i+1}$. Multiplying by
$\mathfrak m$ gives the same inclusion at the next index,
so the dimensions then stay constant. In particular failure
of $h_i(F)\ge i$ implies failure at all larger indices.

By Noetherianity the closed subsets stabilize, say from index
$J+1$ on, with $J$ depending only on $N,D$. An arc of order $J$
therefore forces $h_i(F)\ge i$ for every $i$. We finish by
checking directly that the dimensions are bounded if the
origin is an isolated zero. In that case choose a polynomial
$g$ equal to one at the origin and zero on all the other
irreducible components of the common zero set. Each $gx_\nu$
vanishes on the entire zero set. By the Nullstellensatz there
is an integer $a$ such that $(gx_\nu)^a\in(F)$ for every $\nu$.
Since $g$ is invertible modulo $\mathfrak m^i$, each $x_\nu^a$
vanishes in the quotient defining $h_i(F)$. Thus
$h_i(F)\le a^N$ for every $i$, a contradiction.

A positive-dimensional component through the origin contains a
curve through it, by successive hyperplane sections.

\end{proof}

We first apply the two lemmas to curves. In this case no choice
of the next coefficient is necessary.

\pdfbookmark[2]{Incidences with complex curves}{bmcurves}
\begin{cor}[Curves]\label{curves}
Let $P\subset\C^d$ and let $\XX$ consist of $n$ distinct
irreducible curves of degree at most $D$. Let $s\ge2$ be an
integer and suppose that any $s$ distinct points are marked
together on at most $b$ curves. Then
\[
                 I\le m+(s-1)n+C_{D,s}\cost(m,n).
\]
The marks may include singular points.
\end{cor}
\begin{proof}
First count the smooth marks. After one partition the remaining
tangent lines at each point coincide. Choose the normalized vector
$x_1$ on this line. Given a common arc of order $j$, apply the
partition to the order $j$ equations at one copy per point. For a
curve the next coefficient is unique since $T_pX\cap\ker\lambda=0$.
By Lemma~\ref{next} these coefficients agree for every remaining
pair. Repeat up to order $J$. Two irreducible curves containing
a common curve are equal, so Lemma~\ref{termination} leaves at most
one mark per point. Apply Lemma~\ref{charging} with $B=M=m$.

There are $O_D(n)$ singular marks. To see this, work in the affine span of each
original curve, of dimension $a\le D$ by the degree bound recalled
at the end of Section~\ref{other}. For $a=1$ there is nothing to
prove. Otherwise choose $a-1$ equations of degree at most $D$ with
independent differentials at one smooth point, as in
Section~\ref{local}. An $(a-1)$-rowed Jacobian minor nonzero there
vanishes at each singular point, where the tangent space has
dimension at least two. Its degree is at most $(a-1)(D-1)$.
B\'ezout gives the assertion. In the range $b m^s\ge n$
the extra $O_D(n)$ is absorbed by $\cost(m,n)$. Otherwise apply \eqref{excess} to the
original configuration at once.
\end{proof}

For surfaces, pairwise intersections of the lines of possible
coefficients suffice as soon as their directions span at least
three dimensions. This explains the three-space condition in
Theorem~\ref{surfaces}.

\begin{proof}[Proof of Theorem~\ref{surfaces}]
We may work after the projection of Section~\ref{local}. To check
the condition on three-spaces it suffices to preserve the spans
of triples of tangent planes, since two distinct planes in a
three-space span it.

Start with one partition with $h=2$. At each point the remaining tangent planes meet
pairwise along at least a line. Whenever all the current planes at a point lie in a
space of dimension at most three, reserve those labels for the last step at that point.
All other points have, by Lemma~\ref{pencil}, a common line, unique since at least two
tangent planes differ. Choose $x_1$ on that line normalized as above.

At order $j$, apply one partition for all unfinished positions \eqref{arcj} to the order
$j$ systems with the indicated marks. Count the incidences kept. Again reserve the
remaining family at a point if its original tangent planes span dimension at most three.
Otherwise, by Lemma~\ref{next}, the possible next coefficients form affine lines such
that lines of different directions intersect. Their directions span at least three
dimensions. Indeed the original planes are the direct sums of $\C x_1$ with their lines
in $\ker\lambda$. Choose three of the affine lines with independent directions. They are
concurrent, since otherwise their three pairwise intersections would give a triangle in
a plane. Every further line has direction independent of some two of the chosen
directions, so it too passes through the same point. This reasoning includes different
objects with the same original tangent plane. Take this common point as $x_{j+1}$.

We need at most $J-1$ such applications, stopping as soon as order $J$ is obtained. At
that point any unfinished family has size at most $c_p$ by Lemma~\ref{termination}. The
number, degree and ambient dimension of the equations of every order used here are
bounded in terms of the initial data.

At all reserved points the tangent planes lie in a three-space.
Use the proof of Corollary~\ref{contact} on these remaining
marks, returning to the original positions. More explicitly,
record the common three-space when two planes differ, then record
the individual planes. After the first step there are at most
$q_p$ distinct planes, and after the second at most $q_p$ marks,
since all the planes already lie in that three-space. All reserved
points can be treated together, whatever the order at which they
were reserved.

Thus there are at most $\max(c_p,q_p)$ incidences still to be charged at each point, and
the same bound holds for the number of copies of each point in each application. The
procedure satisfies Lemma~\ref{charging} with \eqref{surfaceM}. This proves the assertion.
\end{proof}

\section{Two criteria in higher dimensions}\label{other}
For $k\ge3$ two tangent spaces can have an intersection of intermediate dimension. We
give two further ways to handle such configurations. The first criterion uses just
linear spaces and the existence of common curves. It allows arbitrarily high contact
orders. The second concerns configurations with several different
intersection dimensions.

The reason for the first condition is the following. Suppose that
two tangents meet in a line $L$. A third tangent meeting both
must contain $L$, unless it meets their sum in dimension at least
two. Thus controlling the number of exceptions forces a common
direction along which we can use Section~\ref{higher}.

\begin{theorem}\label{spreadcontacts}
Let $k\ge2$ and define $c_p$ as in Theorem~\ref{surfaces}. For each $p$ assume that
whenever $X,Y\in\XX_p$ are distinct and their tangent spaces meet nontrivially, there
are at most $r_p$ other labels $Z\in\XX_p$ such that
\begin{equation}\label{largemeet}
 \dim\big(T_p Z\cap(T_p X+T_pY)\big)\ge2.
\end{equation}
Then
\[
 I\le \sum_p c_p+un+
 C_{k,D,s,u}\left(\sum_{p:\XX_p\ne\varnothing}(1+r_p)+\cost(m,n)\right).
\]
\end{theorem}
\begin{proof}
We continue with the notation after projection, which preserves the dimensions in
\eqref{largemeet}. First apply the partition with $h=2$. At a point with more than $r_p+2$
remaining labels there are two whose tangent spaces meet in a line. Otherwise any pair
of labels violates the assumed bound on the other labels, since all pairwise
intersections are nonzero. Write $T,T'$ for such a pair, $L=T\cap T'$ and $W=T+T'$. Each
other plane not counted in \eqref{largemeet} meets $T$ and $T'$ nontrivially. It
consequently meets $W$ precisely in $L$. Charge at most $r_p$ exceptions directly and
keep the rest with the two chosen labels. We have a common line and start \eqref{arcj}.

After a partition at order $j$ we either finish a family of size at most $r_p+2$, or
choose two remaining members with tangent intersection exactly the common line, by the
same argument. For these two the affine spaces of possible next coefficients intersect
by Lemma~\ref{next}, in a unique point $z$ since their directions meet trivially in
$\ker\lambda$. Each further member not counted in \eqref{largemeet} meets each of their
original tangent spaces exactly in $L$. Its affine space therefore meets both
coefficient spaces. The difference of the two meeting points belongs to $T_p Z\cap
W\cap\ker\lambda=0$. Hence this coefficient space contains $z$. Charge the at most $r_p$
exceptions and continue. There are boundedly many steps, and any family attaining order
$J$ costs at most $c_p$. Each application uses at most $m$ positions.
Lemma~\ref{charging} proves the bound.
\end{proof}

For example, the tangent spaces may all share a line at a point, with any three of the
spaces modulo that line forming a direct sum. In this case $r_p=0$. One still has to
control common curves, but there is no quadratic test. The system of arc equations can
have very high order even for one such family.

The next criterion uses the two constructions of Section~\ref{lifts}
repeatedly. If a group of tangent spaces contains $K$ and lies
in $W$, we would like to enlarge $K$ or shrink $W$. We need a
hypothesis which lets us do this after dividing the group into
boundedly many subsets.

\begin{theorem}\label{ramsey}
Assume $a_p\le a$ for every $p$. Suppose there is an integer $g\ge3$ with the following
property at every marked point. Whenever $g$ distinct tangent $k$-spaces have the same
positive pairwise intersection dimension, some three of them have either the same
pairwise intersection or the same pairwise sum. Then
\[
 I\lesssim_{k,D,s,u,a,g} m+n+\cost(m,n).
\]
It suffices to check the condition on spaces represented by labels no two of which have
second-order contact at the point.
\end{theorem}

The condition permits arbitrary intersection dimensions. In particular it holds if all
nonzero intersections of different tangent spaces belong to a bounded list at each
point, or if their corresponding sums belong to a bounded list. It also holds with $g=3$
under \eqref{adj}, by Lemma~\ref{pencil}. A convenient equivalent formulation for the
triple in the theorem is that its common intersection has the same dimension as a pair
intersection, or that its total span has the same dimension as a pair span.

\begin{proof}
We work at a fixed scale. At a point keep a group of labels and two subspaces
$K\subseteq W$ such that
\[
 K\subseteq T_pX\subseteq W
\]
for every label in this group. Initially $K=0$ and $W=V$. Apply a partition recording
$K$ in \eqref{sub}, and on the remaining incidences a partition recording $W$ in \eqref{sup}.
Count the kept incidences at each step. When $K=0$ the first partition is just the
original one. For any two remaining labels $i,j$ without second-order contact, writing
$T_i,T_j$ for their spaces, Lemma~\ref{two} gives
\begin{equation}\label{strict}
 K\subsetneq T_i\cap T_j,\qquad T_i+T_j\subsetneq W.
\end{equation}

Choose a maximal sequence of different remaining labels by the following rule. For every
earlier pair $i,j$ without second-order contact the next space $T_l$ must satisfy both
\[
 T_i\cap T_j\not\subseteq T_l,\qquad T_l\not\subseteq T_i+T_j .
\]
This sequence has bounded length. Indeed classify its pairs by second-order contact, and
all other pairs by the dimension of their tangent intersection, a positive integer by
\eqref{strict}. The finite Ramsey theorem gives, in any sufficiently long sequence, either
$a+1$ pairwise contacts or $\max(g,3)$ labels without pairwise contact having constant
pair dimension. In the latter case the spaces are distinct, since in the equal-space
case the third term already violates the rule. The three spaces supplied by the
hypothesis contradict the rule at the latest of their indices.

Charge the boundedly many sequence labels at this point. Every remaining label is
covered by one of the two conditions opposite to the displayed rule for some pair $i,j$
of the sequence without contact. Assign it to one such condition, choosing just one in
case of several possibilities. For that group replace $K$ by $T_i\cap T_j$ or replace
$W$ by $T_i+T_j$, respectively. The integer $\dim W-\dim K$ strictly decreases in both
cases by \eqref{strict}. The number of resulting groups and the number of iterations are
bounded in terms of $k,a,g$, since the projected ambient dimension is bounded.

To implement this argument for all points, order the groups at each step in any one list
of bounded length. For each index and each pair of dimensions use one common application
over all points having such a group, using the actual subspaces at the individual points
as additional coordinates. Each point then occurs at most once in that application. The
rank bound for one variety is paid only a bounded number of times. The total direct
charge is $O_{k,a,g}(m)$. Apply Lemma~\ref{charging} to finish.
\end{proof}

\termhead{Scope of the tests.}
Here is a configuration in which Theorem~\ref{ramsey} need not apply. In
$V=\C^3\oplus\C^3$ take $T_i=H_i\oplus \ell_i$ where $H_i$ are planes through zero with
every three normals independent and $\ell_i$ are lines through zero with every three
directions independent. Distinct $T_i$ meet in lines, but any three have zero common
intersection and span $V$. Thus neither of the two triple identities is automatic.
This example concerns only the tangent spaces. Our argument leaves open whether
isolated pairwise intersections
and the counting hypothesis suffice in general.

\termhead{Objects with singular points.}
There is a version of the second-order estimate for bounded-degree algebraic sets of
dimension at most two, with singular incidences allowed. Test \eqref{arc} on \emph{all}
polynomials vanishing on the given sets, and suppose $a_p\le a$. Then
$I\lesssim_{D,a,s,u}m+n+\cost(m,n)$. To see this, split each set into boundedly many
smooth locally closed pieces of dimensions zero, one and two. Assign every mark to one
piece. A common arc on two such smooth pieces gives a common arc in the original sets.
Make this decomposition in the original space before projecting, and preserve the first
two derivatives of the pieces by the generic projection described above. We justify the
uniform bounds in the next paragraph. Apply Corollary~\ref{contact} separately to the
positive dimensions, using the closures of the pieces and marking only their smooth
positions. The number of labels increases by a bounded factor. Each original object
marks a point on only one piece, so splitting does not increase the left side of
\eqref{excess}, by superadditivity of $(z-u)_+$ for $z\ge0$. Zero-dimensional pieces cost
$O_D(n)$.

For this reduction one can take each irreducible component separately. An irreducible
affine variety of dimension $j$ and degree $e$ spans an affine space of dimension at
most $j+e-1$ by the usual degree bound for a nondegenerate projective variety applied to
its closure. Thus the ambient dimension needed to stratify each single component is
bounded even when the original ambient dimension varies. Here is also a direct
construction of the pieces in its span. Take a basis of its degree at most $e$
equations, as in the projection argument. The locus where their Jacobian has the
expected rank is precisely the smooth locus, by the differential criterion and the
separation of tangent directions at smooth points. The complement has smaller dimension
and bounded degree by the minors and B\'ezout. Repeat on its irreducible components and
resolve any overlaps by assigning marks to just one component at each step. In this
paragraph the degree of a reducible set is the sum over its components. These arguments
give the asserted uniformity.

\section{Applications to matrices and polynomial images}\label{applications}
The applications use different parts of the incidence theorem.
For matrices we use the estimate for flats, often with only some
incidences marked. For polynomial images in two variables we will
need to allow tangencies between surfaces. In both cases the
first question is how to choose the marked incidences.

\subsection*{The sum-product problem for matrices}
Write $\F=\R$ or $\C$ and let $M_k(\F)$ denote the $k$ by $k$
matrices over $\F$. For finite sets write
\[
 A+B=\{a+b:a\in A,\ b\in B\},\qquad
 AB=\{ab:a\in A,\ b\in B\}.
\]
Put $L(t)=\log(2t)$ for $t\ge1$. How small can $|A+A|$ and $|AA|$
be simultaneously? For matrices both can be small even when every
member has determinant one. Take
\[
                A=\left\{\begin{pmatrix}1&j\\0&1\end{pmatrix}:
                                    1\le j\le N,\ j\in\mathbb Z\right\}.
\]
Then $|A+A|=|AA|=2N-1$. All differences here are singular. Chang
\cite{Chang} considered the following hypothesis instead.

\begin{theorem}[Matrices]\label{main}
Let $A\subset M_k(\F)$ have $N\ge1$ elements. Suppose that
\begin{equation}\label{chang}
 \det(a-a')\ne0\qquad(a,a'\in A,\ a\ne a').
\end{equation}
Then
\begin{equation}\label{prod}
 |A+A|\,|AA|\gtrsim_k \frac{N^{75/29}}{L(N)^{20/29}}.
\end{equation}
In particular,
\begin{equation}\label{max}
 \max\{|A+A|,|AA|\}\gtrsim_k
 \frac{N^{75/58}}{L(N)^{10/29}}.
\end{equation}
The matrices themselves may be singular.
\end{theorem}

No commutativity is assumed. Under \eqref{chang}, the estimate
of Solymosi and Tao \cite[Corollary 2.9 and Remark 2.10]{ST}
gives the power $5/4-\varepsilon$. Indeed use left multiplication
by members of $A$ on the real vector space $M_k(\F)$, taking
both sets of vectors to be $A$. Our exponent is
$75/58=1.29310\ldots$. Solymosi and Wong \cite[Theorem 4]{SW}
obtained $4/3$ up to logarithms for invertible matrices assuming
in addition that distinct quotients $ab^{-1}$ have invertible
differences, with a constant depending on the largest condition
number. See also \cite{Tao,SV}. The constant in \eqref{max} depends
only on $k$.

Here is the direct application of the incidence estimate. Suppose
first that all members of $A$ are invertible. In $M_k(\F)^2$ take
the points of $(A+A)\times AA$ and the $N^2$ flats
\[
                 y=(z-b)d,\qquad b,d\in A.
\]
Every flat contains the $N$ points $(x+b,xd)$, $x\in A$. Two
different slopes have invertible difference by \eqref{chang}.
Consequently two distinct flats have at most one point in common.
Writing $M=|A+A|\,|AA|$, Corollary~\ref{flatfirst} gives
\[
                   N^3\le M+N^2+C_k(MN^2)^{2/3}.
\]
It follows that $M\gtrsim_k N^{5/2}$. This recovers the exponent
$5/4$ without an $\varepsilon$. How can we improve this exponent?

We count the solutions of
\begin{equation}\label{firsttest}
               x+b=c,\qquad xd=e,\qquad x\in A,
\end{equation}
allowing $b,c$ to range over arbitrary sets of matrices and $d,e$
over arbitrary sets of invertible matrices. We no longer know that
two slopes have invertible difference. At the point $(c,e)$,
however, a selected slope is $d=x^{-1}e$. For two different
selected slopes we have
\[
                d-d'=x^{-1}(x'-x)(x')^{-1}e .
\]
This matrix is invertible by \eqref{chang}. Two distinct graphs
selected at the same point therefore meet only at that point.
This gives both transversality and the two-point condition with
constant one. Thus \eqref{flat} applies with $r=1$.

The gain comes from using \eqref{firsttest} many times. For instance,
we may take $c$ to run through sums having many representations,
and $e$ through products having many representations. The incidence
bound then limits how often the same $x$ can contribute to both
counts. In Section~\ref{select} we find a large subset on which we
can control all the additive counts and a possibly different large
subset for the multiplicative counts. Section~\ref{grow} converts
this information into growth. Singular matrices are easier to
handle separately. If all members have the same rank less than $k$,
then \eqref{chang} gives $|AA|\ge N^2/2$ by Lemma~\ref{sing}.

One may ask how many singular differences can be allowed.
The relevant parameter is the largest size of a subset in which
\emph{every} difference is singular. We write $\G_k(\F)$ for
the group of invertible matrices.

\begin{samepage}
\pdfbookmark[2]{Allowing singular differences}{bmgeneral}
\begin{theorem}[Allowing singular differences]\label{general}
Suppose $A\subset\G_k(\F)$ has $N$ elements. Let $r$ be the largest size of a subset of
$A$ in which all pairwise differences are singular. Then
\begin{equation}\label{generalbound}
 |A+A|\,|AA|\gtrsim_k N^2 \frac{(N/r)^{17/29}}{L(N/r)^{20/29}}.
\end{equation}
If $T$ and all $a+T$, $a\in A$, are invertible, the same lower bound holds for
\begin{equation}\label{shift}
 |AA|\,|(A+T)(A+T)|.
\end{equation}
\end{theorem}
\end{samepage}

For example if $A$ consists of invertible two by two diagonal
matrices, $r$ is the maximum multiplicity of an entry in either
coordinate. Indeed if any two ordered pairs agree in at least
one coordinate, either all first coordinates are equal or all
second coordinates are equal. In a Cartesian product $S\times S$
with $|S|=\sqrt N$ we have $r=\sqrt N$. In this case one would
expect to be able to apply a one-dimensional argument twice.
The same power is available for arbitrary subsets.

\begin{theorem}[Diagonal matrices]\label{diag}
Let $A$ be any set of $N$ diagonal $q$ by $q$ matrices over $\F$. Then
\begin{equation}\label{diagest}
 (|A+A|\,|AA|)^{1/2}\gtrsim_q
 \frac{N^{75/58}}{L(N)^{(109(q-1)+10)/29}} .
\end{equation}
\end{theorem}

Equivalently, $A$ is any $N$-element subset of $\F^q$ and multiplication
is coordinatewise. Zeros and repeated coordinates are allowed.
For the real case Mudgal \cite[Theorem 1.1]{Mud} obtained
$1+\delta_1/q$ up to logarithms for the maximum, where $\delta_1$
is a one-dimensional sum-product gain. In \eqref{diagest} the power
of $N$ is independent of $q$. The proof proceeds one coordinate at
a time by estimating $\tau$ on slices of $A$. The only incidence
estimate needed for Theorem~\ref{diag} is the classical point-line
theorem over $\F$.

\subsection*{Matrix actions}
Suppose $\M$ is a set of $N$ matrices satisfying \eqref{chang} and
$V,W\subset\F^k$ each have size $N$. Put $\M W=\{Mw:M\in\M,w\in W\}$.
The argument with flats gives
\[
                  |V+W|\,|\M W|\gtrsim_k N^{5/2}.
\]
This is the form of the problem in \cite[Corollary 2.9]{ST}.
We will account for the possible repetition of the graphs
$y=M(x-v)$ when $M$ is singular. For $V=W$ or $V=-W$ we obtain
a larger exponent.

\goodbreak
\begin{theorem}[Matrix actions]\label{vectors}
Let $\M\subset M_k(\F)$ and $W\subset\F^k$ each have size $N$. Suppose $\M$ satisfies
\eqref{chang}. For either sign one has
\begin{equation}\label{asym}
 |W\pm W|^{29}\,|\M W|^{34}\gtrsim_k N^{80}/L(N)^{10}.
\end{equation}
Thus $\max\{|W\pm W|,|\M W|\}\gtrsim_k N^{80/63}/L(N)^{10/63}$. Furthermore
\begin{equation}\label{pms}
 |\M W\pm\M W|\gtrsim_k N^{46/29}/L(N)^{10/29}.
\end{equation}
\end{theorem}

\begin{cor}[Division algebras]\label{oct}
Let $B,C$ be $N$-element subsets of any fixed finite-dimensional real algebra with
bilinear multiplication and no zero divisors. For example, they may be arbitrary sets of
octonions. Then
\[
 \max\{|C+C|,|BC|\}\gtrsim \frac{N^{80/63}}{L(N)^{10/63}},
 \qquad |BC\pm BC|\gtrsim \frac{N^{46/29}}{L(N)^{10/29}} .
\]
The constants depend only on the dimension.
\end{cor}
\begin{proof}
Use $W=C$ and the linear maps $x\mapsto bx$ for $b\in B$. Their pairwise differences are
injective. No associativity is used.
\end{proof}

Mendelsohn \cite{Mend} gives the larger exponent $4/3$ up to a logarithm for
inverse-closed octonion sets. Corollary~\ref{oct} imposes no closure condition. For
quaternions stronger bounds for the ordinary sum-product problem are available \cite{BL}.

\subsection*{Polynomial images}
We next give an application of the incidence estimates with
tangencies. How small can $A+F(A)$ be for a polynomial map
$F$? Even for $(x,y)\mapsto(x^d,y^d)$, the set $A$ may lie on
one coordinate line or have many points on each of many such lines.

\begin{theorem}[Polynomial maps in two variables]\label{poly}
Let $F=(F_1,F_2):\C^2\to\C^2$ have degree $d\ge2$. Write $H=(H_1,H_2)$ for its
homogeneous terms of degree $d$. Assume
\[
                     H^{-1}(0)=\{0\}.
\]
If no nonzero linear combination of $H_1,H_2$ is the $d$th power of a linear form, then
for every $A\subset\C^2$ of size $N\ge1$,
\begin{align}
 |A\pm A|\,|F(A)\pm F(A)|&\gtrsim_d N^{75/29}/L(N)^{20/29},\label{poly1}\\
 |A\pm F(A)|&\gtrsim_d N^{75/58}/L(N)^{10/29}.\label{poly2}
\end{align}
For every homogeneous map $F=H$ with $F^{-1}(0)=\{0\}$, whether
or not the span of $F_1,F_2$ contains a power, one has
\[
 \min\big\{|A\pm F(A)|,\ (|A\pm A|\,|F(A)\pm F(A)|)^{1/2}\big\}
                 \gtrsim_d \frac{N^{75/58}}{L(N)^{119/29}} .
\]
The signs can be chosen independently.
\end{theorem}
We refer to the linear combinations of $H_1,H_2$, up to a
nonzero scalar, as their pencil. For example the first estimates
apply to
\[
 F(x,y)=(x^d-y^d,xy^{d-1})+\text{terms of smaller degree},\qquad d\ge3 .
\]
Indeed the coefficient of $x^{d-1}y$ vanishes throughout the pencil and neither pure
monomial power belongs to it. The homogeneous example illustrates the issue with first
derivatives. At arguments on $y=0$ the derivatives kill the $y$-axis. After translation
to a common point these graphs even agree in that direction through order $d-2$.

The homogeneous result includes the coordinatewise power map on an arbitrary finite set
in $\C^2$. Section~\ref{slices} gives higher-dimensional extensions. In particular, in
suitable input and output coordinates one may use any triangular map whose $j$th
coordinate is a polynomial of degree between $2$ and $d$ in $x_j$ for each fixed choice
of $x_1,\ldots,x_{j-1}$. The coefficients can depend arbitrarily on those earlier
coordinates. The power of $N$ is unchanged in every fixed dimension.

In this application the analogue of \eqref{firsttest} is
$x+b=c$, $F(x)+d'=e$. The varieties are the translates of the
graph of $F$. At two arguments $x,x+h$ the relevant map is
\[
                           x\longmapsto F(x+h)-F(x).
\]
When the pencil of the leading forms contains no power, only
boundedly many directions of $h$ can give a level set of positive
dimension. There is a second, similar list for the linear
combinations of the two derivatives. Off a bounded number of
curves these two observations allow us to apply
Corollary~\ref{surfeasy}. We give a separate argument on the curves.
If a homogeneous pencil contains a power, independent linear changes
of coordinates in the domain and range put $F$ in the form
$(x^d,P(x,y))$. The same argument by slices then applies both to this map and to
diagonal matrices.

\section{From incidences to estimates for sums and products}\label{select}

We start with the matrix problem and assume for now that all
the matrices are invertible. The argument after Theorem~\ref{main}
gave $|A+A|\,|AA|\gtrsim_k N^{5/2}$. There are two steps to
improving the exponent. We first use incidences to find large
subsets on which we can bound the average size of an intersection
with a translate. We then use this information to count repeated
products. Only the first step uses geometry.

For a finite nonempty set $X$ in a group $G$ put
\begin{equation}\label{tau}
 \tau(X)=\sup_{B,C}
 \frac{|\{(x,b)\in X\times B: xb\in C\}|}{(|B||C|)^{2/3}},
 \qquad
 \kappa(X)=\frac{\tau(X)^3}{|X|^2},
\end{equation}
where $B,C$ range over nonempty finite subsets of $G$. We use
subscripts $+$ and $\times$ when we need to distinguish addition
from multiplication. We have $|X|^{1/3}\le\tau(X)\le |X|^{2/3}$. For the lower bound take $B$
to consist of the identity and $C=X$. For the upper bound use the geometric mean of
$|B||C|,|X||B|,|X||C|$. Thus $1/|X|\le\kappa(X)\le1$. The quantity $\tau$ is monotone
under inclusion. Inverting $X$ exchanges the roles of $B$ and $C$ in the numerator, so
$\tau(X^{-1})=\tau(X)$.

What does a small value of $\kappa(X)$ tell us? Taking $B=X$
and $C=XX$ in \eqref{tau} gives
\[
                 |XX|\ge |X|\kappa(X)^{-1/2}.
\]
For example, if $U,V\subset A$ have size at least $N/2$ and
$\kappa_+(U)\kappa_\times(V)\lesssim_k N^{-1}$, this already
recovers $N^{5/2}$ for the product of the two sizes. The gain
will come from replacing $1/2$ by $17/29$, up to a logarithm.
It remains to see why we may find such $U,V$. They may even be disjoint, since
$U+U\subset A+A$ and $VV\subset AA$ suffice.

Suppose $A$ is a set of $n$ labels, and $f_i:A\to G_i$ are injections into two groups,
$i=1,2$. For nonempty auxiliary sets $B,C$ in $G_i$ call
\[
 s(x)=\frac{|\{b\in B:f_i(x)b\in C\}|}{(|B||C|)^{2/3}}
\]
a test for $i$. Then $\tau(f_i(X))$ is the supremum of $\sum_{x\in X}s(x)$. We write
$S=\sum_A s$ for the total mass of the test.

For tests $s,t$ for the two groups, the quantity $\sum_A st$
counts, up to normalization, the solutions of two equations with
the same $x$. This is the quantity we can estimate by incidences.
We need a bound for the product of two suprema, where the two
tests may concentrate on disjoint sets. This is why we pass to
subsets in the following lemma.

\begin{lemma}\label{frac}
Let $1\le r\le n$. Suppose that for any tests $s,t$ for the two
groups, with masses $S,T$ respectively,
\begin{equation}\label{mixed}
        ST\ge nr^{1/3}\quad\Longrightarrow\quad
        \sum_{x\in A}s(x)t(x)\le C r^{1/3}.
\end{equation}
Then there are $X,Y\subseteq A$, both of size at least $n/2$, such that
\[
 \tau(f_1(X))\tau(f_2(Y))\lesssim_C nr^{1/3},
 \qquad
 \kappa(f_1(X))\kappa(f_2(Y))\lesssim_C r/n .
\]
\end{lemma}
\begin{proof}
Choose $X$ minimizing $a=\tau(f_1(X))$ over sets of size at
least $n/2$. Every such set then admits a first test of mass at
least $a/2$ on that set. We use these tests to majorize the
indicator of another large set $Y$.

Start with $w=0$. While $U=\{x:w(x)<1\}$ has size at least
$n/2$, take a first test $s$ with $\sum_U s\ge a/2$. Replace
$w$ by $w+\lambda s$, where
\[
             \lambda=\min_{\substack{x\in U\\s(x)>0}}
                           \frac{1-w(x)}{s(x)} .
\]
At least one point leaves $U$. Since $w+\lambda s\le1$ on $U$,
the increase in $\sum_A\min(w,1)$ is exactly
$\lambda\sum_U s\ge\lambda a/2$. This sum never exceeds $n$,
so the coefficients used in all the steps satisfy
$\sum\lambda\le2n/a$.

At termination put $Y=\{x:w(x)\ge1\}$. For a second test $t$ of
mass $T>2nr^{1/3}/a$, every test used above satisfies the
hypothesis in \eqref{mixed}. Hence
\[
 \sum_Y t\le\sum_A wt\le Cr^{1/3}\sum\lambda\le 2Cnr^{1/3}/a .
\]
For smaller $T$ the bound is immediate. Take the supremum and
use \eqref{tau}.
\end{proof}

\termhead{The linear terms in an incidence bound.}
For the four auxiliary sets $B,C,D,E$ write $b,c,d,e$ for their
sizes. We will use \eqref{mixed} whenever the unnormalized count
$(bcde)^{2/3}\sum_A st$ is bounded by a constant times
\begin{equation}\label{incmix}
                   r^{1/3}(bcde)^{2/3}+rce+bd .
\end{equation}
Indeed let $u\le v$ be the two sizes $b,c$ in increasing order.
The numerator of $S$ is at most both $nu$ and $uv$, by
injectivity. Thus
\[
 S^2\le\frac{(nu)(uv)}{(uv)^{4/3}},
 \qquad \frac{v}{(uv)^{2/3}}\le\frac{n}{S^2}\quad(S>0).
\]
Applying the same estimate to $T$ gives, when $ST\ge nr^{1/3}$,
\[
 \frac{rce+bd}{(bcde)^{2/3}}
 \le 2r\frac{\max(b,c)}{(bc)^{2/3}}\frac{\max(d,e)}{(de)^{2/3}}
 \le \frac{2rn^2}{(ST)^2}\le 2r^{1/3}.
\]
This proves \eqref{mixed} from \eqref{incmix}.

\section{Growth from weak third moments}\label{grow}
We prove the group estimate needed below. This section uses no geometric results. We
include the asymmetric abelian case for the application to $A+F(A)$. For $0<\delta\le1$ put
\[
 \Phi(\delta)=\delta^{-17/29}L(1/\delta)^{-10/29}.
\]
Here $L(t)=\log(2t)$ as before.

\begin{prop}\label{growth}
In an arbitrary group, if $|X|=n$, then
\[
 |XX|\gtrsim n\Phi(\kappa(X)).
\]
In an abelian group, if $|X|=|Y|=n$, then
\begin{equation}\label{xy}
 |X+Y|\gtrsim n\big(\Phi(\kappa(X))\Phi(\kappa(Y))\big)^{1/2}.
\end{equation}
\end{prop}

The argument for growth adapts the method of Rudnev and Stevens,
Cushman and Zhi \cite{RS,Cu,Zhi} and uses the notion of control
studied by Shakan and Bloom \cite{Sh,Bloom}. The power $17/29$
occurs in the work of Zhang, Wang and Zeng \cite{ZWZ} for real
sets and in Zhi's estimate \cite[Theorem 1.2]{Zhi} for abelian
groups with strong third moment control. We need a weak third
moment estimate and have to distinguish the two quotients
$xy^{-1}$ and $x^{-1}y$ in a noncommutative group.

\begin{proof}[Proof of Proposition~\ref{growth}]
We use multiplicative notation in both cases, writing $\one_U$ for
the indicator of $U$. Thus either $X=Y$
or the group is abelian. Put
\[
      K=|XY|/n,\qquad \alpha=\kappa(X),\quad \beta=\kappa(Y),
      \qquad L_\alpha=L(1/\alpha),\quad L_\beta=L(1/\beta).
\]
Write $f*g(z)=\sum_{ab=z} f(a)g(b)$. For $U\subseteq X$ let
\[
 l_U=\one_U*\one_{U^{-1}},\qquad r_U=\one_{U^{-1}}*\one_U,\qquad
 E(U)=\sum_z l_U(z)^2=\sum_z r_U(z)^2 .
\]
The equality follows by writing $ab^{-1}=cd^{-1}$ as
$c^{-1}a=d^{-1}b$. Put $e_U=E(U)/n^3$ and use the same
notation for subsets of $Y$.

It suffices to bound the energies of large subsets. Indeed, if
$U\subseteq X$, $V\subseteq Y$ have size at least $n/2$, then
\begin{equation}\label{eneed}
 \frac{n^3}{16K}\le\|\one_U*\one_V\|_2^2
     =\sum_z r_U(z)l_V(z)\le n^3\sqrt{e_Ue_V}.
\end{equation}
For the first inequality use $|UV|\le Kn$ and Cauchy--Schwarz.
The identity counts $uv=u'v'$ by the common value of
$(u')^{-1}u=v'v^{-1}$.

To obtain an upper bound we count the pairs of products
$(u_1v,u_2v)$ with a prescribed quotient $u_1u_2^{-1}$. The
advantage is that the number of collisions of this map is
controlled by \emph{third} moments, for which \eqref{tau} gives a
good estimate.

\termhead{Third moments.}
For finitely supported $f$ write
\[
 \nr{f}{q}=\sup_{t>0}t|\{x:|f(x)|\ge t\}|^{1/q}.
\]
For $q>1$ this is comparable to
$\sup_D |D|^{1/q-1}\sum_D|f|$, with constants depending only on
$q$. For one direction take level sets. For the other sum the
bound $\nr{f}{q}j^{-1/q}$ for the $j$th largest value.

For $U\subseteq X$ we have
\begin{equation}\label{third}
 \max\{\nr{l_U}{3}^3,\nr{r_U}{3}^3\}\le \alpha n^4,
 \qquad
 \sum_z (l_U(z)^3+r_U(z)^3)\lesssim \alpha n^4 L_\alpha .
\end{equation}
Indeed let $f$ be either quotient count and $D=\{z:f(z)\ge t\}$.
For $l_U$ use $B=U^{-1}, C=D$ in \eqref{tau}. For $r_U$ use
$B=D,C=U$, counting pairs $u\in U,d\in D$ with $ud\in U$.
In either case
\[
 t|D|\le\sum_D f\le \tau(X)(n|D|)^{2/3},
 \qquad t^3|D|\le \alpha n^4 .
\]
To sum $f^3$, the values below $n\sqrt{\alpha}$ contribute at
most $\alpha n^2\sum f\le\alpha n^4$. Each dyadic range above
this contributes $O(\alpha n^4)$ by the weak bound. There are
$O(L_\alpha)$ such ranges since $f\le n$.

We will also need the distribution of the smaller values of
$l_U$. Put $p=12/7$ and
\[
                 F(U)=n^{-19/6}\nr{l_U}{p}^2 .
\]
The normalization makes $F(U)\le1$, since $l_U$ has mass at
most $n^2$ and maximum at most $n$. The choice $2/p=7/6$
will follow from the collision count below. Interpolating the
two weak estimates gives
\begin{equation}\label{interp}
                    e_U\lesssim F(U)^{2/3}\alpha^{2/9}.
\end{equation}
Indeed put $A=\nr{l_U}{p}$ and $B=\alpha n^4$. For any $a>0$,
\[
 E(U)=2\int_0^\infty t|\{z:l_U(z)>t\}|\,dt
 \lesssim A^p a^{2-p}+B/a ,
\]
using the weak $p$ bound below $a$ and \eqref{third} above $a$.
For $U\ne\varnothing$ take $a^{3-p}=B/A^p$. This gives
$E(U)\lesssim A^{4/3}B^{2/9}=n^3 F(U)^{2/3}\alpha^{2/9}$.

\termhead{Counting pairs of products.}
Take $U,V$ as in \eqref{eneed}, taking $U=V$ in the
noncommutative case. For $0<\theta\le1/16$ let
\[
 P=\{z:(\one_U*\one_V)(z)\ge \theta |U||V|/(Kn)\},
             \qquad g=\one_P*\one_{P^{-1}} .
\]
At most $\theta |U||V|$ products, counted with multiplicity,
fall outside $P$. Let $R$ consist of the $u\in U$ for which
$uv\in P$ for at least $3|V|/4$ choices of $v$. Thus
$|U\setminus R|\le4\theta|U|$.

For $t>0$ put $D=\{z:l_R(z)\ge t\}$. There are at least
$t|D|$ pairs $(u_1,u_2)\in R^2$ with $u_1u_2^{-1}\in D$.
Each $u_i$ excludes at most $|V|/4$ choices of $v$, so at least
$|V|/2$ choices give both products in $P$. The images of these
triples
\[
                         (u_1v,u_2v)
\]
have quotient $u_1u_2^{-1}$, so there are at most
$\sum_{z\in D}g(z)$ different images. A collision satisfies
\[
                  (u'_1)^{-1}u_1=(u'_2)^{-1}u_2=v'v^{-1}.
\]
Thus even on $U^2\times V$ the total number of collisions is
\begin{equation}\label{collisions}
 \sum_z r_U(z)^2 l_V(z)
 \lesssim n^4(\alpha L_\alpha)^{2/3}(\beta L_\beta)^{1/3}
\end{equation}
by H\"older and \eqref{third}. By Cauchy--Schwarz the square of
the number of triples is at most the number of different images
times the number of collisions. Using $|V|\ge n/2$ and
$\sum_D g\lesssim\nr{g}{6}|D|^{5/6}$ gives
\[
 (nt|D|)^2\lesssim
 n^4(\alpha L_\alpha)^{2/3}(\beta L_\beta)^{1/3}
               \nr{g}{6}|D|^{5/6}.
\]
After division the power of $|D|$ on the left is $7/6=2/p$.
Taking the supremum over $t$ gives
\begin{equation}\label{levelcount}
 F(R)\lesssim
   (\alpha L_\alpha)^{2/3}(\beta L_\beta)^{1/3}
                  n^{-7/6}\nr{g}{6}.
\end{equation}

\termhead{Estimating the number of possible images.}
The definition of $P$ gives
\[
 g\le \frac{(Kn)^2}{\theta^2|U|^2|V|^2}\,
            \one_U*\one_V*\one_{V^{-1}}*\one_{U^{-1}}.
\]
The convolution is $\one_V*l_U*\one_{V^{-1}}$. For $U=V$ the
factors are already in this order. Otherwise we use commutativity.
This puts the same $l_U$ that we wish to estimate in the middle.

For nonnegative finitely supported $f$ and $1\le |W|\le n$,
write $\tau=\tau(W)$. We use
\begin{align}
 \nr{\one_W*f}{3}&\lesssim \tau\|f\|_1^{1/5}\nr{f}{p}^{4/5},\label{weak1}\\
 \nr{\one_W*f}{6}&\lesssim (\tau n)^{1/2}\nr{f}{3}.\label{weak2}
\end{align}
The same bounds hold for $f*\one_{W^{-1}}$ by inversion. To prove them put
$\mu(t)=|\{x:f(x)>t\}|$. Write $f=\int_0^\infty\one_{\{f>t\}}\,dt$
and apply \eqref{tau} on each level. For every finite set $D$,
\[
 \sum_D(\one_W*f)
 =\int_0^\infty \sum_D(\one_W*\one_{\{f>t\}})\,dt
 \le \tau |D|^{2/3}\int_0^\infty\mu(t)^{2/3}\,dt .
\]
Hence the weak $3$ norm is bounded by $\tau$ times the last
integral. To prove \eqref{weak1}, use the mass bound up to $a$
and the weak $p$ bound thereafter. Since $2p/3=8/7$,
\[
 \int_0^\infty\mu(t)^{2/3}\,dt
 \lesssim \|f\|_1^{2/3}a^{1/3}+\nr{f}{p}^{8/7}a^{-1/7}.
\]
Balancing the terms gives $\|f\|_1^{1/5}\nr{f}{p}^{4/5}$
up to a constant. For \eqref{weak2} the
convolution with $\min(f,a)$ is bounded by $na$, while
\[
 \nr{\one_W*(f-a)_+}{3}
       \lesssim \tau\nr{f}{3}^2\int_a^\infty t^{-2}\,dt
       =\tau\nr{f}{3}^2/a .
\]
Consequently
\[
 |\{z:(\one_W*f)(z)>2na\}|
 \lesssim \left(\frac{\tau\nr{f}{3}^2}{na^2}\right)^3 .
\]
Taking sixth roots and multiplying by $2na$ proves \eqref{weak2}.

Apply \eqref{weak1} to $\one_V*l_U$ and then \eqref{weak2} to the
convolution with $\one_{V^{-1}}$. This gives
\[
 \nr{g}{6}
 \lesssim \frac{K^2}{\theta^2 n^2}
       \tau(V)^{3/2} n^{1/2}
       \|l_U\|_1^{1/5}\nr{l_U}{p}^{4/5}.
\]
Now $\|l_U\|_1\le n^2$, $\tau(V)^{3/2}\le\beta^{1/2}n$ and
$\nr{l_U}{p}^{4/5}=n^{19/15} F(U)^{2/5}$. Thus
\begin{equation}\label{g}
           n^{-7/6}\nr{g}{6}
      \lesssim \theta^{-2}K^2\beta^{1/2}F(U)^{2/5}.
\end{equation}
Combining \eqref{levelcount} and \eqref{g},
\begin{equation}\label{feed}
 F(R)\lesssim\theta^{-2} B_X F(U)^{2/5},\qquad
 B_X=K^2\alpha^{2/3}\beta^{5/6}L_\alpha^{2/3}L_\beta^{1/3}.
\end{equation}

\termhead{Iteration.}
If $F(R)$ were comparable to $F(U)$ for a fixed $\theta$,
\eqref{feed} would immediately give $F(U)\lesssim B_X^{5/3}$.
Otherwise we can replace $U$ by $R$. We choose $\theta$ so
that every such replacement halves $F$ and the total number
of discarded elements is at most $n/2$.

Start with $U=X$. At each step take $V=U$ if $X=Y$,
and otherwise keep $V=Y$ fixed. The quantities $n,K,\alpha,\beta$
refer throughout to the original sets. While $F(U)>C B_X^{5/3}$ take
\[
                   \theta=c B_X^{1/2} F(U)^{-3/10}.
\]
Choose $c$ large enough that \eqref{feed} gives $F(R)\le F(U)/2$.
The successive thresholds increase by a factor at least $2^{3/10}$
and are at most $c C^{-3/10}$. Thus through any number of
replacements the total number of discarded elements is at most
\[
         4n\sum\theta\le
         \frac{4nc C^{-3/10}}{1-2^{-3/10}} .
\]
Choose $C$ sufficiently large that this is less than $n/2$
and every $\theta$ is at most $1/16$. This justifies the use
of \eqref{feed} at every step. The process stops since $F$ decreases strictly on
a finite collection of sets. By \eqref{interp} the final set satisfies
\begin{equation}\label{eupper}
                    e_U\lesssim B_X^{10/9}\alpha^{2/9}.
\end{equation}
For distinct sets in an abelian group interchange $X,Y$ to get
the corresponding estimate for $e_V$. For a square take $V=U$.
Let $B_Y$ denote $B_X$ with $\alpha,\beta$ interchanged. Then
$B_XB_Y=K^4(\alpha\beta)^{3/2}L_\alpha L_\beta$. Hence by
\eqref{eneed} and \eqref{eupper},
\[
 K^{-1}\lesssim (B_XB_Y)^{5/9}(\alpha\beta)^{1/9}
 = K^{20/9}(\alpha\beta)^{17/18}(L_\alpha L_\beta)^{5/9}.
\]
It follows that $K\gtrsim(\alpha\beta)^{-17/58}
(L_\alpha L_\beta)^{-5/29}$. For a square $\alpha=\beta$,
giving the exponent $17/29$.
\end{proof}

\begin{cor}\label{twogrowth}
In the setting of Lemma~\ref{frac} put $D_i=f_i(A)$. Then
\begin{equation}\label{twog}
 |D_1D_1|\,|D_2D_2|\gtrsim_C n^2\frac{(n/r)^{17/29}}{L(n/r)^{20/29}} .
\end{equation}
If the two groups are the same abelian group, we also have
\[
 |D_1\pm D_2|\gtrsim_C n\frac{(n/r)^{17/58}}{L(n/r)^{10/29}}.
\]
For abelian groups either self-sum in \eqref{twog} may be replaced by a self-difference.
\end{cor}
\begin{proof}
Take the two large subsets from Lemma~\ref{frac} and if necessary reduce them to a
common size $\lceil n/2\rceil$. The two controls $\alpha,\beta$ still satisfy
$\alpha\beta\lesssim_C r/n$ by monotonicity of $\tau$. Now apply
Proposition~\ref{growth}. For differences use $\tau(-D)=\tau(D)$. Finally $L_\alpha
L_\beta\le \log(4/(\alpha\beta))^2/4$. The function $t^{17/29}/L(t)^{20/29}$ is
increasing for $t$ sufficiently large and comparable to one on bounded subintervals of
$[1,\infty)$. These facts give the stated forms.
\end{proof}

\section{Matrices}\label{matrix}
We verify \eqref{incmix} twice. In both cases a marked point
determines the slope once we specify $x\in A$. We need only
check when two such slopes have singular difference.

\begin{proof}[Proof of Theorem~\ref{general}]
Use the maps $f_1(x)=x$ in the additive group and $f_2(x)=x$ in the multiplicative
group. The unnormalized pairing of the two tests counts
\begin{equation}\label{matinc}
 x+b=c,\qquad xd=e,\qquad x\in A,\quad
 b\in B,\ c\in C,\ d\in D,\ e\in E.
\end{equation}
Here $B,C$ are arbitrary sets of matrices, while $D,E$ are arbitrary sets of invertible
matrices. Use the points $(c,e)\in C\times E$ and the graphs
\[
 y=(z-b)d\qquad(b\in B,\ d\in D).
\]
Select only incidences with $x=c-b\in A$. Each selected incidence records exactly one
solution. The graphs are distinct since the slope and then $b$ can be recovered.

At a fixed point $(c,e)$ a selected graph determines a distinct $x$, since $b=c-x$ and
$d=x^{-1}e$. Its direction is $(z,zd)$ as $z$ varies. For two such graphs,
\begin{equation}\label{difference}
 d-d'=x^{-1}(x'-x)(x')^{-1}e .
\end{equation}
Thus they are transverse if $x'-x$ is invertible. Moreover, if several selected graphs
contain two distinct points, all their pairwise slope differences are singular. Indeed
subtraction gives $(c-c')(d_1-d_2)=0$ with $c\ne c'$. By \eqref{difference} at the first
point there can be at most $r$ graphs. Applying \eqref{flat} with both parameters equal
to $r$ gives \eqref{incmix}. Corollary~\ref{twogrowth} now proves \eqref{generalbound}.

For the shifted products take the two maps $x$ and $x+T$ in the multiplicative group.
Count $xb=c$, $(x+T)d=e$ with all auxiliary matrices invertible. The graphs are
\[
 y=z b^{-1}d+Td.
\]
The intercept determines $d$ since $T$ is invertible, and the slope then determines $b$.
At a selected point $(c,e)$ the slope matrix is
\[
 b^{-1}d=c^{-1}x(x+T)^{-1}e
 =c^{-1}\big(I-T(x+T)^{-1}\big)e .
\]
Hence a difference of two slope matrices is invertible exactly when $x-x'$ is
invertible. Again $x$ determines the graph at a fixed point. The same two incidence
conditions hold, proving \eqref{shift}.
\end{proof}

For Theorem~\ref{main} it remains to deal with singular matrices.
The point is that the image of a product $ab$ is contained
in the image of $a$.

\begin{lemma}[Singular factors]\label{sing}
Suppose $A$ satisfies \eqref{chang} and all its members have the same rank $s<k$. Then
$|AA|\ge |A|^2/2$.
\end{lemma}
\begin{proof}
Write $n=|A|$. We may assume $n\ge2$, so $s>0$. For distinct $a,c\in A$ the images of
$a$ and $c$ span $\F^k$, since the image of $a-c$ is contained in their sum. In
particular $\im a\cap\im c$ is a proper subspace of $\im a$. If $ab=cd$, the image of
$ab$ lies in this intersection. For fixed $a,c$ this is possible for at most one $b$.
Otherwise $\im a(b-b')=\im a$ would be contained in the same proper subspace. Given
$a,c,b$, there is at most one $d$, since $c(d-d')=0$ and $d\ne d'$ would force $c=0$.
For $a=c$ the same argument gives $b=d$. Thus there are at most $n^2+n(n-1)$ product
collisions, proving the assertion by Cauchy--Schwarz.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Some rank occurs at least $N/(k+1)$ times. In full rank apply Theorem~\ref{general} with
$r=1$ to this subset. Otherwise use Lemma~\ref{sing} and $|A+A|\ge N$. Taking square
roots of \eqref{prod} gives \eqref{max}.
\end{proof}

\section{Shifted products and independent sets}\label{quot}
For $Y$ in a group write $Y^{-1}=\{y^{-1}:y\in Y\}$. For these applications the two
inputs to the product can be unrelated. The order of the factors will matter.

\begin{theorem}\label{independent}
Under the assumptions on $A,T$ for \eqref{shift}, we have
\begin{equation}\label{mquot}
 \min\{|A(A+T)|,\ |A(A+T)^{-1}|\}\gtrsim_k
 N (N/r)^{11/38}/L(N/r)^{6/19}.
\end{equation}
If $A,B\subseteq\G_k(\F)$ each have size $N$ and the largest sizes of their respective
subfamilies with pairwise singular differences are $r_A,r_B$, put $t=N/\sqrt{r_A r_B}$. Then
\begin{equation}\label{mcross}
 |A\pm B|\,|AB|\gtrsim_k N^2 t^{11/19}/L(t)^{12/19}.
\end{equation}
\end{theorem}

In Section~\ref{grow} the same quotient count occurred on both
sides of \eqref{feed}. For two different sets in a noncommutative
group the product $UV^{-1}$ instead produces $l_U$ on one side
and $r_V$ on the other. These functions can have different
distributions, but the two quotient counts of any one set have
the same second moment. We therefore iterate an estimate for
the product of the two energies.

\begin{lemma}\label{cross}
Let $X,Y$ have size $n$ in any group, with $\kappa(X)=\alpha$, $\kappa(Y)=\beta$. Then
\[
 |XY^{-1}|\gtrsim n(\alpha\beta)^{-11/38}(L_\alpha L_\beta)^{-3/19}.
\]
\end{lemma}
\begin{proof}
Use the notation of Section~\ref{grow} with $K=|XY^{-1}|/n$.
For $U\subseteq X$, $V\subseteq Y$ of sizes at least $n/2$ use
the popular products of $U,V^{-1}$ at threshold
$\theta |U||V|/(Kn)$. Retain $U',V'$ with at least three
quarters of their partners giving such products, losing at most
a $4\theta$ fraction of each set. The pairs of products are now
$(u_1v^{-1},u_2v^{-1})$. Thus the collision count in \eqref{collisions} becomes
$\sum_z r_U(z)^2r_V(z)$, while
\[
 g\le \frac{(Kn)^2}{\theta^2|U|^2|V|^2}
                       \one_U*r_V*\one_{U^{-1}} .
\]
The first change leaves \eqref{levelcount} unchanged. For the
second, the outer factors in \eqref{g} use $\tau(U)$, and for the
middle factor H\"older gives
\[
 \nr{r_V}{p}^p\le\sum_z r_V(z)^p
       \le n^{4/7} E(V)^{5/7}=n^{19/7}e_V^{5/7}.
\]
Thus in \eqref{g} we replace $\beta^{1/2}$ by $\alpha^{1/2}$ and
$F(U)^{2/5}$ by an upper bound $e_V^{1/3}$. We obtain
\[
 F(U')\lesssim\theta^{-2} K^2\alpha^{7/6}\beta^{1/3}
             L_\alpha^{2/3}L_\beta^{1/3} e_V^{1/3}.
\]
By \eqref{interp},
\[
 e_{U'}\lesssim\theta^{-4/3} K^{4/3}\alpha\beta^{2/9}
              L_\alpha^{4/9}L_\beta^{2/9} e_V^{2/9}.
\]
For $V'$ apply the same reasoning to the inverse output. Put $h=e_Ue_V$. Multiplication gives
\[
 e_{U'}e_{V'}\lesssim\theta^{-8/3}B h^{2/9},\qquad
 B=K^{8/3}(\alpha\beta)^{11/9}(L_\alpha L_\beta)^{2/3}.
\]
Start from $X,Y$ and repeat with $\theta=cB^{3/8}h^{-7/24}$ until $h\le C B^{9/7}$. For
$c$ large the product of energies halves each time. For $C$ sufficiently large the
thresholds sum to less than $1/8$ by geometric growth. At termination $K^{-2}\lesssim h$
by Cauchy--Schwarz on $UV^{-1}$. Hence
\[
 K^{-2}\lesssim K^{24/7}(\alpha\beta)^{11/7}(L_\alpha L_\beta)^{6/7},
\]
which proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{independent}]
For \eqref{mquot} use the shifted tests of Section~\ref{matrix} and Lemma~\ref{frac}.
Take equally large subsets of the two images of size $\lceil N/2\rceil$ with control
product $\lesssim_k r/N$. Apply Lemma~\ref{cross} with the second subset and also with
its inverse, using $\tau(Y^{-1})=\tau(Y)$. Bound the two logarithms as in
Corollary~\ref{twogrowth}.

For \eqref{mcross} apply the additive and multiplicative selection separately to $A$ and
$B$. Thus we have subsets of $A,B$ with additive controls $a,b$ and possibly different
subsets with multiplicative controls $c,d$. Again passing to inverses preserves the
controls. All sizes may be taken equal to $\lceil N/2\rceil$, and $abcd\lesssim_k
t^{-2}$. Use \eqref{xy} and Lemma~\ref{cross}. For $u\ge1$,
\[
 u^{17/58}L(u)^{-10/29}\gtrsim u^{11/38}L(u)^{-3/19}
\]
by the strict inequality of the powers. Multiplying the two bounds and using the
arithmetic-geometric mean on the four logarithms gives \eqref{mcross}.
\end{proof}

\section{Matrix actions}\label{action}
There are two uses of the incidence bound here. If the image
$\M W$ is small, we bound $\kappa$ on a large subset of $W$.
To estimate $|\M W\pm\M W|$ we instead use the representations
of popular values of $Mw$ to bound $\kappa$ on a subset of the
image.

Put $H=\M W$ and $h=|H|$. We may assume $N\ge2$, so $N\le h\le N^2$. The lower bound
follows by applying the matrices to any nonzero vector of $W$.

\termhead{Assigning representatives.}
A singular $M$ can give the same graph $y=M(x-v)$ for several
values of $v$. To account for this, take a set $U$ of $N$ vectors.
Then the number of triples $(M,u,u')$ with $Mu=Mu'$ is at most
$N^2+N(N-1)$, since for $u\ne u'$ only one $M$ can kill $u-u'$. By Cauchy--Schwarz,
\begin{equation}\label{represent}
 \sum_{M\in\M}|MU|\ge N^2/2 .
\end{equation}
In particular for any $N$-element $V$ use this with $U=V$. There are at least $N^2/2$
distinct graphs $y=M(x-v)$, each having at least $N$ points of $(V+W)\times H$. Graphs
of the same slope are disjoint when distinct, and graphs of different slopes are
transverse and meet at most once. Thus \eqref{flat} gives $|V+W|h\gtrsim_k N^{5/2}$, as
asserted before Theorem~\ref{vectors}.

\termhead{Control of the input.}
Use \eqref{represent} with $U=W$. For each $M$ choose $W_M\subseteq W$ with exactly one
representative of each image under $M$. At least $N/3$ elements of $W$ occur in $N/4$ or
more of these sets. Call their set $X$.

For arbitrary nonempty additive auxiliary sets $B,C$ we may arrange $b=|B|\ge c=|C|$, by
replacing $(B,C)$ by $(-C,-B)$ if needed. Write $R$ for the number of $x+u=v$ with $x\in
X$, $u\in B$ and $v\in C$. For each such triple and each $M$ with $x\in W_M$ mark the
point $(v,Mx)$ on the graph $y=M(z-u)$. Identify repeated graphs. At a point of a given
graph its slope $M$ and the second coordinate recover $x$ by the choice of $W_M$, so
$u=v-x$ is recovered as well. Thus after identification there are at least $NR/4$
incidences. By \eqref{flat},
\[
 NR\lesssim_k (chNb)^{2/3}+ch+Nb .
\]
For $b>Nc$ use $R\le Nc$ directly. Otherwise $b/(bc)^{2/3}\le N^{1/3}$, while
$(ch/N)/(bc)^{2/3}\le h/N\le h^{2/3}/N^{1/3}$. In either case
\[
 \tau(X)\lesssim_k h^{2/3}N^{-1/3},\qquad
 \kappa(X)\lesssim_k h^2/N^3.
\]
Apply \eqref{xy} to $X,\pm X$, using $L(1/\kappa(X))\le L(N)$. This gives
\[
 |W\pm W|\gtrsim_k N (N^3/h^2)^{17/29}/L(N)^{10/29},
\]
proving \eqref{asym}.

\termhead{Control of the image.}
A direct pigeonhole argument over dyadic ranges would cost a
logarithm. We can afford a small power of $p/N$, where $p$ is
the number of popular values. For $z\in H$ let $a(z)$ count representations $Mw=z$
with $w\in W\sm\{0\}$. Each nonzero
$w$ determines at most one $M$ for a given $z$, so $a(z)\le N$ and $\sum_z a(z)\ge N^2/2$.
There is a set $P$ of $p\gtrsim N$ elements, all having at least $\nu$ representations, with
\begin{equation}\label{layer}
 p\nu\gtrsim N^2(N/p)^{1/10}.
\end{equation}
Indeed, arrange the counts in decreasing order and ignore the first $\lfloor
N/4\rfloor$. If the count of rank $j>N/4$ were always less than
$cN^2j^{-1}(N/j)^{1/10}$, the remaining sum would be $O(cN^2)$, a contradiction for
small $c$. Take $P$ to be the first $j$ elements at a rank where this fails.

For $B,C$ as before, let $R$ now count $z+u=v$ with $z\in P$, $u\in B$, $v\in C$. Use
points $(w,v)$ and graphs $y=Mx+u$. Then
\[
 \nu R\lesssim_k (N^2bc)^{2/3}+N(b+c).
\]
If the linear terms dominate then $R\lesssim_k Nb/\nu$ since
$b\ge c$. Combining this twice with $R\le pc$ gives
\[
 \frac{R^3}{(bc)^2}\lesssim_k
 \frac{N^2p}{c\nu^2}\le\frac{N^4}{\nu^3},
\]
since $p\nu\le N^2$. The mixed term gives
the same last estimate. Thus by \eqref{layer}
\[
 \kappa(P)\lesssim_k \frac{N^4}{\nu^3p^2}\lesssim N^{-1}(p/N)^{13/10}.
\]
Using $p\le N^2$ and \eqref{xy} gives
\[
 |H\pm H|\gtrsim_k \frac{N^{46/29}}{L(N)^{10/29}}
      (p/N)^{1-(13/10)(17/29)}.
\]
The last exponent is positive, which proves \eqref{pms} and finishes
Theorem~\ref{vectors}. \hfill$\square$

\section{Polynomial images in two variables}\label{graphs}
For a scalar polynomial the translates of its graph are curves.
Two distinct marked points determine only boundedly many
translates, by a single difference equation. In two variables
a level set of a difference map could contain a curve. There is
a second issue specific to surfaces. We must control how many
of the tangent planes at a point can lie in a three-space. We
will see that only boundedly many directions can cause either
problem.

Throughout this section the constants can depend on $d$. We will find
\begin{equation}\label{pieces}
 U\subset A,\qquad V\subset F(A),\qquad |U|=|V|=m\gtrsim N,
 \qquad \tau(U)\tau(V)\lesssim m.
\end{equation}
Indeed, then $\kappa(U)\kappa(V)\lesssim 1/m$, and Proposition~\ref{growth} gives both
estimates as in Corollary~\ref{twogrowth}. The two subsets need not correspond to each
other under $F$. We assume for now that no member of the pencil
is a power of a linear form. The homogeneous case with a power
in the pencil is treated at the end of Section~\ref{slices}.

\termhead{Translated graphs.}
Let $X\subseteq A$ be of size $\gtrsim N$ and suppose $F$ is injective on $X$. For $h\ne0$ put
\[
 D_h(x)=F(x+h)-F(x).
\]
The following two conditions on $X$ suffice for \eqref{pieces}.
\begin{enumerate}
\item Whenever $x,x+h\in X$, the point $x$ is isolated in the complex level set of
$D_h$ through $x$.
\item For any nonzero row vector $\lambda$ and any row vector $u$, there are $O(1)$
solutions in $X$ of $\lambda DF(x)=u$.
\end{enumerate}
To see this, use the maps $x,F(x)$ into the two additive groups. The pairing in
Lemma~\ref{frac} counts, before normalization,
\[
 x+b'=c,\qquad F(x)+d'=e,\qquad
 (b',c,d',e)\in B\times C\times D\times E,\quad x\in X.
\]
Use the points $(c,e)$ and the graphs $y=F(z-b')+d'$, marking only these incidences.
These are smooth irreducible surfaces of bounded degree. Two distinct marked points on a
single graph determine differences $h\ne0,v$ in the two coordinates. A graph through
both corresponds to a solution of $D_h(x)=v$ with $x,x+h\in X$. Each such solution is
isolated by the first fact. There are at most $(d-1)^2$ by B\'ezout, and each determines
the translation.

Conversely two graphs at the same marked point have different arguments there, say
$x,x+h$. Their intersection near this point is described in the domain by the level set
of $D_h$ at $x$, so it is isolated. In particular coincident graphs cannot share a mark.
The family may be indexed by the translation parameters as in the introduction. A
three-space in $\C^4$ containing the tangent plane to one of the graphs is given by
$\lambda y=uz$ with $\lambda\ne0$, since this plane projects onto the domain.
Containment is equivalent to $\lambda DF(x)=u$. Each $x$ determines the graph at the
point, so the second fact bounds the number in any three-space. Thus \eqref{three} gives
\eqref{incmix} with $r=1$ and an implicit constant depending only on $d$.
Lemma~\ref{frac}, followed by trimming to equal sizes, gives \eqref{pieces}.

\termhead{Sets on curves.}
We give the argument for an exceptional curve first. The assumption $H^{-1}(0)=\{0\}$
implies that any value of $F$ has at most $d^2$ preimages. The two homogenized equations
of a level set have no common point at infinity, hence no common curve, and B\'ezout
applies. Here we use the projective plane over $\C$. A positive-degree projective curve
meets every line.

If a positive proportion of $A$ is on a bounded-degree irreducible curve which is not a
line, call that subset $Z$. Distinct translates of this curve are distinct as sets.
Otherwise translation by a nonzero vector and its iterates would give a full line on the
curve by polynomial vanishing. Hence distinct translates meet in $O(1)$ points. For
$b=|B|$, $c=|C|$ let
\[
        R=|\{(z,u)\in Z\times B:z+u\in C\}|.
\]
The sum of squared multiplicities on $C$ is at most $R+O(b^2)$,
by counting intersections of pairs of translates. Thus
$R^2\lesssim cR+cb^2$. Put $n=|Z|$. If $R\lesssim c$, use
$R\le nb$ on one factor of $R^3$. If $R^2\lesssim cb^2$, use
$R\le nc$ on the remaining factor. In both cases
$R^3\lesssim n(bc)^2$, so $\tau(Z)\lesssim n^{1/3}$. Take equally
large subsets of $Z$ and $F(Z)$ of size $\gtrsim n$ and use the trivial upper bound on
$\tau$ for the image to obtain \eqref{pieces}.

On a line the translates can agree. We use the nonlinearity
of $F$ along the line instead. We need two observations. First, if a linear
projection $\pi$ is
injective on a finite set $Z$, then $\tau(Z)\le\tau(\pi Z)$. To prove this let $b_i,c_j$
be the sizes of the subsets of $B,C$ projecting to $i,j$. For each $z$ and $i$ the count
above $i$ is at most $\min(b_i,c_{i+\pi z})$. Write $B_l=\{i:b_i\ge l\}$ and define
$C_l$ in the same way. Summing the minimum as a sum over $l\ge1$ gives at most
\[
 \tau(\pi Z)\sum_{l\ge1}(|B_l||C_l|)^{2/3}\le \tau(\pi Z)(bc)^{2/3}.
\]
Here we used Cauchy--Schwarz and $\sum_l |B_l|=b$, $\sum_l |C_l|=c$. Also $\tau$ is
invariant under translations and invertible linear changes of variables by its definition.

Second, for any polynomial $f:\C\to\C$ of degree between $2$ and $d$, the conclusion
\eqref{pieces} holds for any finite input on the complex line with $f$ in place of $F$.
Retain a proportion bounded below in terms of $d$ on which both $f$ and $f'$ are
injective, by keeping one representative of each value in succession. The translated
graph argument now uses curves. For $h\ne0$ the equation $f(x+h)-f(x)=v$ has at most
$d-1$ solutions and the tangent slopes of two curves at a common mark are different by
injectivity of $f'$. Apply \eqref{easy} for curves and Lemma~\ref{frac}.

If a line $a+\C v$ carries a positive proportion of $A$, take the parameter $t$ in
$a+tv$ as input. Choose a linear functional $\pi$ with $\pi H(v)\ne0$. The polynomial
$f(t)=\pi F(a+tv)$ has degree $d$. Apply the preceding observation and lift each
selected value of $f$ to one point of the image. The projection inequality for the image
and a linear coordinate on the input line prove \eqref{pieces}. This finishes the case
of a positive proportion on any curve of bounded degree, by passing to one irreducible
component.

\termhead{The exceptional directions.}
We recall a fact about two linearly independent homogeneous binary forms $P,Q$ of the
same positive degree. Their Jacobian determinant is not identically zero. In the
coordinate $t=x/y$, its vanishing would imply that $(P(t,1)/Q(t,1))'=0$ by Euler's
identity, contradicting independence. In particular $\det DH$ is nonzero as a polynomial
since the two forms have no common projective zero. Its zero set in $\mathbb P^1$
consists of at most $2(d-1)$ points. At each such point $z$, $DH(z)$ has rank exactly
one by $DH(z)z=dH(z)\ne0$.

Form two finite lists, one of column directions $e$ and one of row directions $\lambda$.
For every such $z$ include the kernel of $DH(z)$ and the annihilator of its image
respectively. Choose one nonzero representative per direction. If $h$ is outside the
first list, the leading forms of $D_h$ are $DH(x)h$ and have no common zero at infinity.
All level sets of $D_h$ are finite. Likewise, for $\lambda$ outside the second list the
leading forms $\lambda DH(x)$ have no common zero at infinity, so each level set of
$\lambda DF$ has at most $(d-1)^2$ points.

We now use the assumption that the pencil contains no power of a
linear form. For $\lambda$ on the second list use
\[
             K_\lambda(x)=\det D^2(\lambda F)(x).
\]
Its highest homogeneous part is nonzero. Indeed the two partial derivatives of $\lambda
H$ are independent, since a vanishing directional derivative would make $\lambda H$ a
power of a linear form. Now apply the Jacobian fact to these partial derivatives. Set
aside the curves $K_\lambda(x)=0$. At every remaining point the equation $\lambda
DF(x)=u$ has invertible Jacobian and thus an isolated solution whenever it holds.
B\'ezout bounds the number of such solutions by $(d-1)^2$, even if other components occur.

For $e$ on the first list put
\[
              J_e(x,t)=\det\big(DF(x+te)-DF(x)\big).
\]
The polynomial in $x$ given by $J_e(x,1)$ is nonzero. The two components of $DH(x)e$ are
independent, since a dependence would give a member of the pencil with zero directional
derivative along $e$. Their Jacobian determinant is the highest homogeneous term of
$J_e(x,1)$. Set aside $J_e(x,1)=0$ for each listed $e$. The union of all the sets put
aside has bounded degree. If it contains at least half of $A$, the curve argument gives
\eqref{pieces}.

Otherwise on the remaining set join $x$ to $x+te$ whenever both belong to the set, $e$
is listed, $t\ne0$ and $J_e(x,t)=0$. For any one $x$ the number of neighbors is at most
$2(d-1)$ times the length of the first list. Indeed $J_e(x,t)$
has degree at most $2(d-1)$ in $t$ and is nonzero at $t=1$. The relation is symmetric by
replacing $t$ by $-t$. Repeatedly keeping a vertex and removing it and its neighbors
gives a subset of size $\gtrsim N$ without any such pair. Retain one point per value of
$F$ to get $X$ of size $\gtrsim N$. For a difference $h=te$ from the list, $D_h$ now has
invertible Jacobian at every relevant argument. This proves the first fact about
translated graphs. The argument with $K_\lambda$ proved the second. We have proved
\eqref{pieces} and hence \eqref{poly1} and \eqref{poly2} under the condition on linear
combinations.

\begin{remark}
The proof only requires $H^{-1}(0)=\{0\}$ and the following finite polynomial checks in
the two lists. Each $K_\lambda$ must be nonzero as a polynomial, and each $J_e(x,t)$
must be nonzero as a polynomial in $(x,t)$. In the latter case one may set aside the
zero set of any nonzero coefficient in $t$. For instance this applies to
\[
               F(x,y)=(x^d+xy,\ y^d+xy), \qquad d\ge3.
\]
The two lists for $H=(x^d,y^d)$ consist of the coordinate directions. Both Hessian
determinants are $-1$. For the two column directions $J_e((x,y),1)$ is
$d((z+1)^{d-1}-z^{d-1})$, with $z=x$ or $z=y$ respectively. Thus the smaller logarithms
apply here even though the leading forms are powers.
\end{remark}

\termhead{A shorter argument for homogeneous cubics.}
When $F=H$ has degree three and its pencil contains no cube, one can use just
\eqref{easy}. For $x,x+h$ write $z=x+h/2$. Then
\[
 D_h(x)=DF(z)h+\tfrac14 F(h).
\]
The pair $Q(z)=DF(z)h$ consists of two independent binary quadratics, by the argument
for $J_e$ above. If they have no common factor, invertible linear changes in the domain
and range reduce $Q$ to $(z_1^2,z_2^2)$. Indeed, the determinant of the symmetric matrix
of a form in the pencil has a projective zero, giving a nonzero square. Make it $z_1^2$.
The other form has nonzero $z_2^2$ coefficient. Completing the square and subtracting a
multiple of $z_1^2$ gives the reduction. Each value has at most four preimages. Further,
\begin{equation}\label{qarc}
             Q(z+tu+t^2w)=Q(z)\bmod t^3
\end{equation}
forces $u=0$. For each coordinate the coefficient of $t$ gives this if the base
coordinate is nonzero, and the coefficient of $t^2$ gives it otherwise.

If the quadratics share a factor $\ell$, their other linear factors are independent. In
suitable coordinates $Q$ becomes $(z_1^2,z_1z_2)$, with $z_1=\ell(z)$. Off the kernel of
$\ell$ the Jacobian is invertible and there are at most two preimages there. This kernel
lies in $\det DF=0$ since $DF(z)h=0$ there, and it cannot contain $h$ since
$DF(h)h=3F(h)\ne0$.

For each of the at most four lines of $\det DF=0$, choose a defining linear form $\ell$.
Partition $A$ according as each $\ell(x)$ is zero, is in
\[
 \{z:\Re z>0\}\ \cup\ \{z:\Re z=0,\ \Im z>0\},
\]
or is in the negative of this set. Within a single subset a midpoint can lie on one of
the lines only if both endpoints are on it. Thus for a common factor the midpoint cannot
lie in its kernel. Choose a largest subset and retain one point per $F$-value, giving
$|X|\ge N/(9\cdot3^4)$. We have the two-point bound with $b=4$. A common arc of two
graphs at a mark would have nonzero velocity $u$ in the domain, since the objects are
graphs. Subtracting the equations would give \eqref{qarc}. Thus \eqref{easy} proves
\eqref{pieces} as before.

\section{Triangular maps in all dimensions}\label{slices}
If $A=A_1\times\cdots\times A_q$ and $F$ acts separately on the
coordinates, the growth estimates follow by multiplication. For
an arbitrary $A$ the slices may have very different sizes, and the
two estimates on a slice may be very unequal. We group the slices
according to just two numbers, their size and the bound on $\tau$
for the first operation. The same proof will handle
diagonal matrices.

\begin{theorem}\label{triangle}
Write $x=(x_1,\ldots,x_q)$ with each $x_j$ in $\C$ or $\C^2$. Suppose $F$ has
corresponding coordinates
\[
                   F_j(x)=f_{j,x_1,\ldots,x_{j-1}}(x_j).
\]
For each fixed prefix $(x_1,\ldots,x_{j-1})$ allow either of the following maps
according to the dimension of $x_j$.
\begin{enumerate}
 \item A complex polynomial in one variable of degree between $2$ and $d$.
 \item A polynomial map in two variables of degree between $2$ and $d$ satisfying the first case of Theorem~\ref{poly}.
\end{enumerate}
Arbitrary invertible affine changes of input and output coordinates are allowed,
independently. For every finite $A$ of size $N\ge1$ one has
\begin{equation}\label{tri}
 \min\big\{|A\pm F(A)|,\ (|A\pm A|\,|F(A)\pm F(A)|)^{1/2}\big\}
 \gtrsim_{q,d} \frac{N^{75/58}}{L(N)^{(109(q-1)+10)/29}} .
\end{equation}
The signs are independent. On $\R^q$ take all $q$ coordinates scalar. For every fixed
choice of the preceding inputs suppose the next function is
strictly convex or strictly concave on an interval containing
its input values. Then the same assertion holds with the implied
constant depending only on $q$.
\end{theorem}

For example, in $\C^3$ this gives the power $75/58$ up to logarithms for the map
\[
       (x,y,z)\longmapsto(x^3-y^3,xy^2,z^2+a(x,y)z+b(x,y))
\]
with arbitrary functions $a,b$. On $\R^q$ the result includes coordinatewise
exponentiation followed by any invertible linear map. No product structure of $A$ is needed.

\termhead{One coordinate.}
Each allowed map satisfies \eqref{pieces} on a finite input with uniform constants. The
complex assertions were proved in Section~\ref{graphs}. For the real assertion retain
one preimage per value, losing at most a factor two. The translates of a strictly convex
or strictly concave graph have the following two properties. Any two have at most one
intersection and two distinct points lie on at most one translate, since $f(x+h)-f(x)$
is strictly monotone when $h\ne0$. One may interpolate the finite data by a continuous
strictly convex or strictly concave function on $\R$. For strict convexity, subtract a
sufficiently small positive multiple of $x^2$ to preserve increasing consecutive slopes,
interpolate linearly, extend the tails linearly and add the quadratic back. For
concavity negate first.

Count all incidences of the points with these extended translates.
This gives an upper bound for the number of marked incidences.
Draw edges between consecutive points on each translate. The
graph is simple and has at least $I-n$ edges for $m$ points and $n$ translates. It has a
drawing with $O(n^2)$ crossings, by resolving multiple intersections in small disks and
separating edges at vertices. Indeed two translates meet at most once, so each pair of
edges from distinct translates contributes at most a constant per pair of translates in
this resolution. The number of edges is $O(m+(mn)^{2/3})$ by the crossing inequality. To
see this, for $E$ edges and $C$ crossings a minimal drawing has $E\le 3m+C$ by deleting
one edge per crossing, and adjacent edges need not cross. Keeping each vertex
independently with probability $\rho$ gives $\rho^2 E\le 3\rho m+\rho^4 C$. For $E>6m$
take $\rho=6m/E$. This proves the required incidence bound. The same translated graph
argument and Lemma~\ref{frac} now give \eqref{pieces}. This real one-dimensional
selection is also a consequence of the convex control decomposition in \cite{Bloom,Zhi}.

\termhead{A bound for slices.}
We prove the next two estimates for arbitrary groups in order to
use them also for matrices. Write a finite subset of a product
of two groups as
\[
                  Z=\{(i,z): i\in S,\ z\in Z_i\},
\]
where each $Z_i$ is nonempty. For $|Z|\le N$ we claim
\begin{equation}\label{stau}
              \tau(Z)\lesssim L(N)^{2/3}\tau(S)\max_i\tau(Z_i).
\end{equation}
In testing \eqref{tau} we may restrict to $|B|,|C|\le N^3$, since
otherwise the normalized count is at most one by the trivial bound
$N\min(|B|,|C|)$. Write $b_j,c_l$ for the slice sizes of $B,C$
and $b,c$ for their total sizes. Applying \eqref{tau} inside each
slice bounds the count by
\[
               \max_i\tau(Z_i)\sum_{i\in S,j}(b_jc_{ij})^{2/3}.
\]
Let $B_u=\{j:2^u\le b_j<2^{u+1}\}$ and define $C_v$ similarly.
At most $\tau(S)(|B_u||C_v|)^{2/3}$ pairs $i\in S$, $j\in B_u$
satisfy $ij\in C_v$. Thus the sum is bounded up to a constant by
\[
 \tau(S)\sum_u(2^u|B_u|)^{2/3}\sum_v(2^v|C_v|)^{2/3}
       \lesssim \tau(S)L(N)^{2/3}(bc)^{2/3}
\]
by H\"older. This proves \eqref{stau}.

\begin{lemma}[Selection on slices]\label{slicelem}
Let $A$ consist of $N$ tuples of length $q$ and let $f,g$ map
$A$ to two products of $q$ groups. For either map suppose the
$j$th output depends only on the first $j$ inputs. Fixing the
first $j-1$ inputs gives two maps of the next coordinate.
Suppose there are constants $c>0$, $C\ge1$ such that for every
choice of prefix and every nonempty subset $S$ of the possible
next values, the two images of $S$ contain sets $U,V$ with
\[
           |U|=|V|\ge c|S|,\qquad \tau(U)\tau(V)\le C|U|.
\]
Then there are $U\subseteq f(A)$, $V\subseteq g(A)$ with
\begin{equation}\label{manyslices}
 |U|=|V|=m\gtrsim_{q,c} N/L(N)^{2(q-1)},\qquad
 \tau(U)\tau(V)\lesssim_q C^q m L(N)^{4(q-1)/3}.
\end{equation}
\end{lemma}
\begin{proof}
For $q=1$ this is the assumption. For every prefix $i$ of
length $q-1$ apply the assumption on the last coordinate to get
$U_i,V_i$ of common size $m_i$. Since $\sum_i m_i\ge cN$ and
$1\le\tau(U_i)\le N$, there is a set $S$ of prefixes with
\[
 s\le m_i<2s,\qquad T\le\tau(U_i)<2T,\qquad
                 s|S|\gtrsim_c N/L(N)^2
\]
for some powers of two $s,T$. Trim both sets to size $s$. Their
respective $\tau$ values are at most $2T$ and $2Cs/T$.

Apply the induction hypothesis to $S$ and the two maps of prefixes.
It gives sets $S_1,S_2$ of output prefixes of equal size $l$.
For each element of $S_1$ choose a preimage $i\in S$ and put
the trimmed set $U_i$ over it. Do the same independently with
$S_2$ and the $V_i$. The resulting sets have size
$m=ls\gtrsim_{q,c} N/L(N)^{2(q-1)}$. By \eqref{stau} and induction,
\[
 \tau(U)\tau(V)\lesssim C L(N)^{4/3}\tau(S_1)\tau(S_2)s
       \lesssim_q C^q m L(N)^{4(q-1)/3}.\qedhere
\]
\end{proof}

\termhead{From selection to growth.}
For the sets in \eqref{manyslices},
\[
 \kappa(U)\kappa(V)\lesssim_{q,c,C} L(N)^{4(q-1)}/m.
\]
By Proposition~\ref{growth}, bounding each logarithm by $L(N)$,
\begin{equation}\label{slicegrowth}
 \begin{split}
 \big(|UU|\,|VV|\big)^{1/2}
     &\gtrsim_{q,c,C} m^{75/58} L(N)^{-4(q-1)(17/58)-10/29}\\
     &\gtrsim_{q,c,C} N^{75/58} L(N)^{-(109(q-1)+10)/29}.
 \end{split}
\end{equation}
When the two products of groups are the same abelian group this lower bound
also holds for $|UV|$ and $|UV^{-1}|$. In an abelian group
one may invert either factor of a self-product as well.

\begin{proof}[Proof of Theorem~\ref{triangle}]
Apply Lemma~\ref{slicelem} to the identity map and $F$ in additive
notation. The one-coordinate estimates above verify the hypothesis.
Invertible affine changes of coordinates preserve $\tau$, so we
can apply them to the two resulting sets independently before
using \eqref{slicegrowth}. This gives \eqref{tri}.
\end{proof}

\termhead{Completion of Theorem~\ref{poly}.}
Suppose $F=H$ is homogeneous and its pencil contains a power. In independent linear
coordinates on the input and the output we may write
\[
                         F(x,y)=(x^d,P(x,y)).
\]
Since $H^{-1}(0)=\{0\}$, the coefficient of $y^d$ in $P$ is nonzero. Thus for each fixed
$x$ the second coordinate has degree $d$ in $y$. Apply Theorem~\ref{triangle} with two
scalar coordinates. The independent changes of coordinates are legitimate even for
$A+F(A)$ because \eqref{manyslices} is used before the sum is taken. This proves the
remaining case. \hfill$\square$

\section{Diagonal and block triangular matrices}\label{diagproof}

For diagonal matrices the same coordinate has two roles.
It is viewed in the additive group for sums and in the
multiplicative group for products. We first give a version with
invertible matrix blocks.

\begin{prop}\label{blocks}
Suppose $A$ consists of $N$ block upper triangular matrices over $\F$, with $q$
invertible diagonal blocks of fixed sizes. Suppose the list of diagonal blocks
distinguishes the elements of $A$. For each $j$, fix any values of the first $j-1$
diagonal blocks. Assume that the distinct possibilities for the $j$th block after this
choice have invertible pairwise differences. Then \eqref{diagest} holds with an implied
constant depending on the matrix size.
\end{prop}
\begin{proof}
Project to the lists of diagonal blocks, obtaining a set $S$ of size $N$. Sums and
products project to coordinatewise sums and products, so it suffices to prove the
assertion for $S$. Regard $S$ first as a subset of the product of the additive matrix
groups and then as a subset of the product of the general linear groups.

Apply Lemma~\ref{slicelem} to these two copies of $S$. With any
prefix fixed, every subset of the possible next blocks has
invertible pairwise differences. Thus \eqref{matinc} and
Lemma~\ref{frac} with $r=1$ give the required selection in that
coordinate. Now \eqref{slicegrowth} gives \eqref{diagest}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{diag}]
Retain at least $N/2^q$ elements with the same set of zero coordinates. Delete those
coordinates. If none remain, the retained set is a singleton and the bound follows by
changing the constant. Otherwise apply Proposition~\ref{blocks} with scalar blocks. The
hypothesis on distinct values is automatic. Reinsert the zero coordinates, which changes
neither output size.

In this scalar case the sole incidence input is the bound for points and lines in $\C^2$
due to T\'oth \cite{Toth}, which also covers real configurations. Indeed the graphs
$y=(z-b)d$ of \eqref{matinc} with $d\ne0$ are distinct lines. Counting all incidences
gives the required upper bound on the selected ones. This proves the full logarithmic
estimate using only the point-line theorem.
\end{proof}

In particular the same result holds for any simultaneously diagonalizable family, by
conjugation. In Proposition~\ref{blocks} the injectivity assumption cannot simply be
dropped. The unipotent matrices preceding Theorem~\ref{main} all have the same
diagonal and both outputs have size $2N-1$.

\begin{cor}[A single shifted product]\label{diagshift}
For any set $A$ of $N$ diagonal $q$ by $q$ matrices over $\F$ and any invertible diagonal $T$,
\[
                  |A(A+T)|\gtrsim_q
               \frac{N^{75/58}}{L(N)^{(109(q-1)+10)/29}} .
\]
The same is true for $|A(A+T)^{-1}|$ if all $a+T$ are invertible.
\end{cor}
\begin{proof}
Writing $t_j$ for the $j$th entry of $T$, sort each coordinate according to whether it
equals zero, equals $-t_j$, or is different from both. Retain a largest subset, of size
at least $N/3^q$, and project away the constant coordinates of the first two kinds. As
above, if none remain the assertion is immediate. On the remaining coordinates use the
two maps $x_j,x_j+t_j$ into the multiplicative group. The scalar shifted graphs in
Section~\ref{matrix} are distinct lines since $t_j\ne0$. Thus T\'oth's theorem and
Lemma~\ref{frac} give the same selection on each slice, and Lemma~\ref{slicelem}
applies in the two multiplicative groups.
These are the same abelian group, so \eqref{slicegrowth} gives both assertions.
\end{proof}

\section{What follows from the original theorem of Solymosi and Tao}\label{eps}
Which of the applications require the incidence estimates proved
here? For several of them \cite[Theorem 2.1]{ST} already gives the
same power up to an $\varepsilon$. There is one point to check. The auxiliary sets
in \eqref{tau} have
unrestricted size, so an $\varepsilon$ loss in their sizes need not
immediately give an $\varepsilon$ loss in the size of the original set.

\begin{theorem}\label{uncond}
Using only \cite[Theorem 2.1]{ST} as geometric input one obtains
the following bounds for every $\varepsilon>0$, with constants
also allowed to depend on $\varepsilon$.
\begin{enumerate}
\item Under \eqref{chang}, $|A+A|\,|AA|\gtrsim_{k,\varepsilon}
N^{75/29-\varepsilon}$, allowing singular matrices. In particular
the maximum is $\gtrsim_{k,\varepsilon}N^{75/58-\varepsilon}$.
\item For the shifted products in \eqref{shift} and \eqref{mquot}
with $r=1$, the lower bounds are respectively $N^{75/29-\varepsilon}$
and $N^{49/38-\varepsilon}$ up to constants. For \eqref{mcross}
with $r_A=r_B=1$ the exponent is $49/19-\varepsilon$.
\item For matrix actions the exponents in \eqref{asym} and \eqref{pms}
are $80-\varepsilon$ and $46/29-\varepsilon$, respectively.
This gives $80/63-\varepsilon$ for the maximum in
Corollary~\ref{oct}.
\item The geometric mean in Proposition~\ref{blocks} and the
minimum in \eqref{tri} for complex scalar coordinates are both
bounded below by a constant times $N^{75/58-\varepsilon}$. This
includes the homogeneous binary case whose pencil contains a power.
\end{enumerate}
\end{theorem}
\begin{proof}
For $r=1$ all the flat applications have at most one common selected point on any two
graphs. In fact if two distinct graphs are selected at a point their slopes have
invertible difference, so there is only one common point. Conversely any two distinct
points are marked together on at most one graph. All graphs have degree one, are smooth
and have real dimension half the real ambient dimension. The selected incidences
therefore satisfy all the hypotheses of \cite[Theorem 2.1]{ST}, with the coefficients
over $\C$ treated in real coordinates. In place of \eqref{flat} we have, for every $\eta>0$,
\[
 I\lesssim_{d,\eta} p^{2/3+\eta}q^{2/3}+p+q.
\]

Here $p$ counts points and $q$ counts graphs. A test on $n$ elements with mass $S$
and larger auxiliary size
$v$ has $S\le n v^{-1/3}$. Since $S,T\le n^{2/3}$, the condition $ST\ge n$ in
\eqref{mixed} forces $S,T\ge1$. Thus both sizes in each test are at most $n^3$, so
$p\le n^6$. The proof of
Lemma~\ref{frac} with $r=1$ gives
\[
 \tau(f_1(X))\tau(f_2(Y))\lesssim_{k,\eta} n^{1+6\eta},
 \quad
 \kappa(f_1(X))\kappa(f_2(Y))\lesssim_{k,\eta} n^{-1+18\eta}.
\]
Indeed the mixed term alone incurs the factor $n^{6\eta}$, and the proof there uses just
one such bound in a weighted sum. This proves the matrix assertions by the group
estimates above and Lemma~\ref{sing}, taking $\eta$ sufficiently small in terms of
$\varepsilon$.

For the action estimates, when bounding $\tau(X)$ or $\tau(P)$ it suffices to take tests
of mass at least one, since $\tau(U)\ge |U|^{1/3}$ and the singleton case is immediate.
As $|X|\le N$ and $|P|\le N^2$, both auxiliary sizes are at most $N^6$. There are at
most $N^8$ points in the incidence estimates of Section~\ref{action}. The resulting
factor at most $N^{8\eta}$ in $\tau$ costs at most $N^{24\eta}$ in $\kappa$. Apply the
same argument with sufficiently small $\eta$, absorbing fixed powers of $L(N)$ into the
remaining power of $N$.

For Proposition~\ref{blocks} the estimate for the $\tau$ product at each use of
\eqref{matinc} costs at most $N^{6\eta}$ extra. The induction in
Lemma~\ref{slicelem} costs at most
$N^{6q\eta}$ in the product overall. Taking $\eta$ sufficiently small proves the claim.

For scalar complex polynomials of degrees between $2$ and $d$ the translated graphs in
Section~\ref{graphs} satisfy the published theorem in real dimension four. Complexifying
the real equations gives the graph of the polynomial and its conjugate in separate
variables after a linear change of coordinates. This is a smooth irreducible surface of
degree at most $d^2$. The derivative selection ensures real transversality. Both pair
counts are at most $d-1$ by the difference equation. The same size check for the mixed
tests thus gives \eqref{pieces} with an extra $N^{6\eta}$ in the product
$\tau(U)\tau(V)$. Repeating the slice argument costs at most $N^{6q\eta}$ there,
proving
the last assertion with $\eta$ sufficiently small.
\end{proof}

\termhead{Dependence on the incidence estimates.}
The estimate \eqref{flat} gives the explicit logarithms and the
dependence on $r$ in Theorem~\ref{general}. Theorem~\ref{diag}
and Corollary~\ref{diagshift} use only lines. In
Theorem~\ref{poly} the argument for a general pencil without a
power uses the surface estimate \eqref{three}. For homogeneous cubics
without a cube in the pencil, \eqref{easy} suffices. The logarithm in
Proposition~\ref{growth} comes from \eqref{third} and additional
logarithms occur when we combine slices.

\end{document}